\documentclass[10pt,a4paper]{article}
\usepackage[hmargin=24mm,top=22mm,bottom=23mm,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,indentfirst,microtype,xcolor}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{route}{RGB}{14,71,135}
\tikzset{
  walk/.style={line width=.68pt,postaction={decorate},
    decoration={markings,mark=at position .50 with {\arrow{Stealth[length=4.6pt,width=3.9pt]}}}},
  added/.style={walk,draw=route,line width=1.12pt},
  gone/.style={black!62,dash pattern=on 2.8pt off 2.2pt,line width=.62pt},
  pt/.style={circle,fill=black,inner sep=1.65pt,outer sep=0pt},
  diagram/.style={font=\small,line cap=round,line join=round}
}
\definecolor{termred}{RGB}{165,39,70}
\definecolor{refblue}{RGB}{0,0,208}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=black,
 bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true]{hyperref}
\newcommand{\term}[1]{\textcolor{termred}{\textnormal{\bfseries #1}}}
\newtheoremstyle{paper}{6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.55em}
 {\thmname{#1}\thmnumber{ \textcolor{refblue}{#2}}\thmnote{ \normalfont(#3)}}
\theoremstyle{paper}
\makeatletter
\renewcommand{\tagform@}[1]{\maketag@@@{\color{refblue}(\ignorespaces#1\unskip\@@italiccorr)}}
\renewcommand{\@seccntformat}[1]{{\color{refblue}\csname the#1\endcsname}\quad}
\renewcommand{\@cite}[2]{\textcolor{refblue}{[#1\if@tempswa, #2\fi]}}
\makeatother

\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{5pt plus 2pt minus 2pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fv}{\overrightarrow C}
\newcommand{\bv}{\overleftarrow C}

\hypersetup{pdfauthor={Bo Ning},pdftitle={Minimum degree and Hamilton cycles in path-tough graphs}}
\begin{document}
\begin{center}
{\LARGE Minimum degree and Hamilton cycles in path-tough graphs\par}
\medskip
{\large Bo Ning\textsuperscript{*}\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{College of Computer Science, Nankai University, Tianjin 300350, P.R. China.
Email: \href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}.}
\endgroup
\begin{abstract}
A graph $G$ is path-tough if $G-v$ has a Hamilton path for every vertex $v$.
We prove that a path-tough graph of order $n\ge3$ and minimum degree at
least $(n-2)/3$ has a Hamilton cycle unless it is the Petersen graph.
This proves a conjecture of Schiermeyer. The bound is sharp for every $n\ge9$. The proof is combinatorial for $n\ge21$ and computer-assisted
for smaller orders.
\end{abstract}

\section{Introduction}

If deleting any vertex of a graph leaves
a Hamilton path, must the graph itself have a Hamilton cycle?
The Petersen graph shows that the answer is no, even if each vertex
deletion leaves a Hamilton cycle. Schiermeyer~\cite{Sch} asked whether a minimum
degree of roughly one third of the order rules out every other exception.

All graphs are finite and simple. Let $G$ be a graph of order $n\ge3$. We call $G$ \term{path-tough} if $G-v$ has a Hamilton path for every $v\in V(G)$.
For a graph $F$, let $\pi(F)$
be the minimum number of vertex-disjoint paths covering $V(F)$, with
one-vertex paths allowed. The equivalent definition used by Dankelmann,
Niessen and Schiermeyer~\cite{DNS} is
\begin{equation}\label{cover}
             \pi(G-S)\le |S|\qquad(\varnothing\ne S\subseteq V(G)).
\end{equation}
Indeed, delete the remaining vertices of $S$ from a Hamilton path of
$G-v$, where $v\in S$. The converse follows by taking $S=\{v\}$.
Replacing the path-cover number in \eqref{cover} by the number of
components gives Chv\'atal's condition for $1$-toughness~\cite{Chv}.
Thus every Hamiltonian graph is path-tough, and every path-tough graph
of order at least three is $1$-tough and hence $2$-connected.

The classical theorems of Dirac~\cite{Dirac} and Ore~\cite{Ore}
guarantee a Hamilton cycle in a graph of order $n\ge3$ if its minimum
degree is at least $n/2$, or, more generally, if every two nonadjacent
vertices have degree sum at least $n$. The complete bipartite graph
with parts of orders $r$ and $r+1$ shows the sharpness of both bounds.
Deleting the smaller part leaves $r+1$ components. It is therefore
natural to ask how much the bounds improve if such cuts are excluded.
In 1978, Jung~\cite{Jung} (see also~\cite[Theorem~2]{BMSV}) proved that in a $1$-tough graph of order
$n\ge11$, a degree sum of at least $n-4$ for each nonadjacent pair suffices. More recently, Sanka and
Shan~\cite{SS} obtained an Ore-type condition for every positive
toughness parameter $t$. They showed that a $t$-tough graph of order
$n\ge3$ is Hamiltonian if the degree sum at every nonedge exceeds
$2n/(t+1)-2$, and characterized the non-Hamiltonian graphs at equality.

The passage from components to paths in \eqref{cover} changes the
scale of the improvement. H\"aggkvist~\cite{Hagg} proved that
$\delta(G)\ge8(n-1)/17$ suffices for Hamiltonicity in a path-tough
graph of order $n\ge3$; see Bondy~\cite[p.~53]{Bondy}.
Dankelmann, Niessen and Schiermeyer~\cite{DNS} lowered the threshold to $3n/(6+\sqrt{3})$.
They also proved that a path-tough graph of order at least three with no stable set of three
vertices of degree two has a $2$-factor. Schiermeyer~\cite{SchUpdated} proved an analogue of Jung's theorem
for path-tough graphs: a degree sum greater than $4(n-6/5)/5$
for every pair of nonadjacent vertices suffices for Hamiltonicity
(see also Bauer, Broersma and Schmeichel~\cite[Theorem~35]{BBS}).
The minimum-degree problem
posed by Schiermeyer~\cite{Sch} appears as Conjecture~4.54 in Bondy's
survey~\cite[Section~4.5, p.~53]{Bondy}.

Non-Hamiltonian path-tough graphs have also been studied
from the point of view of vertex deletion. Zamfirescu~\cite{Z17}
called them \term{platypus graphs}. They include the hypohamiltonian
graphs, for which each vertex deletion leaves a Hamiltonian graph,
as well as the hypotraceable graphs, which have no Hamilton path
themselves. Goedgebeur, Neyt and Zamfirescu~\cite[Theorem~1]{GNZ} proved that
a cubic platypus graph exists at every even order at least ten
and at no smaller order. They also proved~\cite[Theorems~11 and~13]{GNZ} that the maximum degree of a platypus graph of order $n$ is at most $n-4$,
and that its vertices of degree $n-4$ form a clique.

For an edge-maximal non-Hamiltonian graph, Zamfirescu's criterion
\cite[Proposition~3.3]{Z17} is particularly simple: the graph is path-tough if and
only if it has no universal vertex. We use this criterion in Appendix~\ref{sec:check}. In a hereditary class, the assertion
that every path-tough member is Hamiltonian is known as the
Steiner--Deogun property. In 2025, Zamfirescu~\cite{Z25} studied its relation to
platypus graphs and showed, in particular, that every tree occurs as
an induced subgraph of a planar platypus graph.

The distinction between a Hamilton path and a Hamilton cycle after
deletion already occurs in the early examples. As Bondy
\cite[p.~54]{Bondy} records, Sousselier observed that the Petersen
graph is hypohamiltonian, and Bondy established the same property
for the Coxeter graph in 1972. Subsequent work asked how many
vertex deletions can leave a Hamilton cycle in a graph which itself
has none. Zamfirescu~\cite{Z22}
characterized the non-Hamiltonian graphs of connectivity two with
a prescribed positive number of Hamiltonian vertex-deleted subgraphs.
For planar graphs, the case of minimum degree four is of particular interest:
Thomassen's theorem rules out planar hypohamiltonian graphs of this
minimum degree~\cite{GGZ}. In 2024, Goedgebeur, Gringore and
Zamfirescu~\cite[Corollary~5]{GGZ} showed that even among $3$-connected planar graphs of minimum degree at least four, having at least $n-24$ Hamiltonian vertex-deleted subgraphs does not imply Hamiltonicity.

Schiermeyer's conjecture requires only a Hamilton \emph{path} after
each deletion and makes no planarity assumption. Instead it prescribes a minimum degree proportional to
the order. We prove the following theorem.

\begin{theorem}\label{main}
Every path-tough graph $G$ of order $n\ge3$ with $\delta(G)\ge(n-2)/3$
has a Hamilton cycle unless $G$ is isomorphic to the Petersen graph.
\end{theorem}

The threshold in Theorem~\ref{main} is $\lfloor n/3\rfloor$. The Petersen graph
is cubic, has order ten and is hypohamiltonian~\cite{GNZ,Z17}.
For every $n\ge9$ there is a different obstruction one degree below
the threshold. Take three disjoint cliques whose orders sum to $n$
and differ by at most one. Choose two vertices from each and add
two disjoint triangles, each meeting all three cliques
\cite[p.~39]{BFV}. See also~\cite[Fig.~1(a)]{BS}. After any vertex deletion, start in the affected clique
and traverse the other two in turn, switching triangles in the middle
clique. A Hamilton cycle would have to enter and leave each clique
at its two chosen vertices. Its edges between cliques would therefore
give a perfect matching in two disjoint triangles. Thus the minimum
degree $\lfloor n/3\rfloor-1$ does not suffice.

The fraction $1/3$ also occurs in a sequence of results on longest
cycles. A cycle is \term{dominating} if the vertices outside it form a
stable set. The Bondy--Nash-Williams theorem~\cite[Theorem~2.16]{Bondy} (see~\cite[p.~159]{NW}) states that every longest cycle
of a $2$-connected graph with minimum degree at least $(n+2)/3$ is
dominating. Bigalke and Jung~\cite{BJ} (see also~\cite[Theorem~6]{BMSV}) obtained the bound $n/3$ for
$1$-tough graphs. Bauer, Veldman, Morgana and Schmeichel~\cite[Theorem~5]{BMSV} replaced the minimum-degree assumption by requiring that every stable
triple have degree sum at least $n$; see also~\cite[Theorem~7]{BSV} for a version with four exceptional families.
Broersma, van den Heuvel and Veldman~\cite[Theorem~1.4]{BHV}
obtained circumference bounds in terms of the union of the
neighbourhoods of vertices in a stable set. For $3$-connected
$1$-tough graphs, Nikoghosyan~\cite[Theorem~2]{Nik}
states the domination result at the threshold $(n-2)/3$ itself.

How many vertices can a dominating longest cycle miss? At minimum
degree at least $n/3$, the result of Bauer et al.~\cite[Corollary~4]{BMSV} gives
a cycle of length at least $5n/6$ in a $1$-tough graph. Their
examples also show that requiring degree sum at least $n$ on
every stable triple does not suffice for Hamiltonicity.
Li~\cite{Li} improved the asymptotic coefficient to $8/9$ using a
variant of Woodall's hopping lemma~\cite{Woodall}.
A conjecture of Bauer et al.~\cite[Conjecture~3, p.~69]{BMSV} predicted
the coefficient $11/12$. The rounded form of the conjecture was
recorded by van den Heuvel~\cite[Conjecture~15, p.~93]{Heuvel}. In a recent preprint, the author~\cite[Corollary~1.3]{Ning} proved that every $1$-tough graph of order $n\ge3$ with $\delta(G)\ge n/3$ satisfies
\[
 c(G)\ge\min\left\{n,\frac{3n+2\delta(G)+1}{4}\right\}
       \ge\frac{11n+3}{12},
\]
where $c(G)$ is the length of a longest cycle.
Without a degree condition, Shan~\cite[Theorem~1.2]{Shan} recently proved that
every $2$-connected $t$-tough graph has a cycle of length at least
a positive constant times $\log n$ for each fixed $t>0$,
settling a conjecture of Broersma, van den Heuvel, Jung and
Veldman~\cite{BHJV93}. By contrast, Theorem~\ref{main} gives a
spanning cycle under the path-cover condition \eqref{cover}, even
when the minimum degree is rounded down from $n/3$, with just one
exception.

We follow Bondy and Murty~\cite{BM} for notation and terminology.
For a graph $F$, let $n(F)=|V(F)|$. We abbreviate $n(G)$, $c(G)$,
$N_G(v)$ and $d_G(v)$ to $n$, $c$, $N(v)$ and $d(v)$, respectively,
and put $N[v]=N(v)\cup\{v\}$. Let $\sigma_3(G)$ be the minimum
degree sum of a stable triple, with value $+\infty$ if none exists.

Section~\ref{sec:sketch} outlines the proof. In Section~\ref{sec:prelim}
we establish the path-cover and longest-cycle lemmas. Section~\ref{sec:proof}
proves Theorem~\ref{main} for $n\ge21$ without computation.
Appendix~\ref{sec:check} gives the computer-assisted proof for
$3\le n\le20$.

\newpage
\section{Outline of the proof}\label{sec:sketch}
In this section, we shall outline the two reductions for $n\ge21$: first to a cycle missing
one vertex, and then to the spacing of that vertex's neighbours.

Suppose that $G$ is a counterexample of order $n\ge21$.
Adding edges preserves both path-toughness and the minimum degree
condition. We may therefore assume that $G$ is edge-maximal
non-Hamiltonian. For each nonedge $uv$, deleting $uv$ from a Hamilton
cycle of $G+uv$ gives a Hamilton $(u,v)$-path in $G$. By the closure theorem of Bondy and Chv\'atal~\cite{BC}
(see~\cite[Theorem~1.1]{BS}), $d(u)+d(v)\le n-1$.

Since $3\delta(G)\ge n-2$, we have
\begin{equation}\label{triple}
 d(u)+d(v)+d(w)\ge n-2
 \qquad\text{for every stable triple }\{u,v,w\}.
\end{equation}
The reduction at a two-vertex cut in Lemma~\ref{cut:contract}
preserves this degree-sum condition but need not preserve the
minimum degree condition: the new vertex has degree two.
Our \term{standing hypotheses} for the auxiliary results are therefore
that $G$ is path-tough and edge-maximal non-Hamiltonian, and that
$\sigma_3(G)\ge n-2$. We state any further assumptions where needed.

Let $C$ be a longest cycle. The neighbours on $C$ of a component of
$G-V(C)$ divide $C$ into segments. Their successors form a stable set.
A path through the component allows us to reverse a segment of $C$;
the longer the path, the more vertices of $C$ the reversal can afford
to miss. This gives upper bounds on the degrees of two or three
successors by shifting their neighbourhoods along $C$. A second
count, on a Hamilton path between two nonadjacent vertices outside $C$, gives a lower bound on the spacing of their common neighbours. Together the
two counts first exclude components of order at least three, then
an edge, and finally two isolated vertices. Thus $c=n-1$.

Now take any vertex $z$ omitted by a longest cycle $C$. The hopping
set $X$ of $z$ contains $N(z)$. Proposition~\ref{bound} gives
\[
 \left\lfloor\frac n3\right\rfloor\le\delta(G)\le d(z)
       \le |X|\le\left\lfloor\frac n3\right\rfloor .
\]
Thus $X=N(z)$, and any vertex whose neighbours all lie in $X$
is adjacent to every member of $X$. This is where the minimum degree
hypothesis is decisive. We use \eqref{cover} to rule out a segment
of length two between consecutive neighbours of $z$. Every segment
then has length at least three, whereas their lengths sum to
$n-1\le3d(z)+1$. Lemma~\ref{lem:nosingle} rules out both possible spacings.

\section{Path covers and longest cycles}\label{sec:prelim}
In this section, we shall give sufficient conditions for joining the paths of a path cover into a Hamilton cycle.
We then use this construction to bound a hopping set and count
neighbours on a longest cycle. The last subsection deals with
two-vertex cuts, so that the counts can be applied on either side of a cut.

\subsection{Joining a path cover}
Given $A\subseteq V(G)$, we wish to join the paths of a cover of $G-A$ through vertices of $A$. We begin by counting the choices that remain when the path
ends are attached one at a time.

Write $N(A)=\bigcup_{u\in A}N(u)$ and
$d_A(v)=|N(v)\cap A|$. Thus $d_{V(C)}(v)$ counts all neighbours of $v$
on $C$, including those joined to $v$ by chords.
For an induced subgraph $H$, we also write $d_H(v)$ for $d_{V(H)}(v)$
when $v\notin V(H)$. We say that $u$ sees $v$ if $uv\in E(G)$
and misses $v$ otherwise.
We count both ends of a one-vertex path, even though they coincide.
Start with vertex-disjoint paths and a disjoint set $A$ of
\term{marks}, initially isolated. An attachment joins a free end
of a path to a mark. We forbid any choice that repeats an edge, creates a cycle or
produces a vertex of degree three.

\begin{lemma}\label{attach}
At the $h$th attachment, at most $\lfloor h/2\rfloor$ marks are forbidden.
If each end of $t$ paths sees at least $t$ marks, we can attach all
ends unless they have the same $t$ neighbours in $A$.
\end{lemma}
\begin{proof}
If $a_i$ marks have degree $i$ for $i=1,2$, then
$2a_2+a_1=h-1$. Only saturated marks and possibly the other end
of the current path are forbidden. This excludes at most
$a_2+\min\{1,a_1\}\le\lfloor h/2\rfloor$ marks. Thus, under the
degree hypothesis, failure is possible only
at $h=2t$, when $a_2=t-1$, $a_1=1$ and the used marks are exactly
the last end's neighbours in $A$. Leave an end with more neighbours
until last. If all ends see exactly $t$ marks but their neighbourhoods
in $A$ differ, choose the first and last ends so that the first can use
a mark missed by the last.
\end{proof}

Call a vertex outside $A$ \term{good} if it sees all of $A$ and \term{bad} otherwise.

\begin{lemma}\label{join}
Let $G$ be path-tough, $2\le a=|A|\le n/2$, and let $D$ be the set
of vertices outside $A$ that are not good. If $G-A$ has $j$ isolated
good vertices and $d(v)\ge a-j+|D|$ for all $v\in D$, then $G$ is
Hamiltonian.
\end{lemma}
\begin{proof}
By \eqref{cover}, we can cover $G-A$ by exactly $a$ paths,
splitting paths if necessary since $n-a\ge a$. Among such covers,
choose one minimizing the number $e$ of end incidences in $D$.
For an end $v\in D$, orient its path towards $v$ and each other
path from an end in $D$ whenever possible. At least $\lfloor e/2\rfloor$
paths start in $D$: each such path accounts for at most two incidences,
and among the remaining paths only the path ending at $v$ can account
for one.
If a neighbour $u$ of $v$ has a successor $u^+$, then $u^+\in D$.
Otherwise replacing $uu^+$ by $uv$ would exchange a bad end for a good
one, even if $u$ and $v$ lie on the same path. These successors
are distinct and none is an initial vertex. Of the $a$ terminal
vertices, neither $v$ nor any of the $j$ isolated good vertices
is a neighbour of $v$. Hence
\begin{equation}\label{endcount}
 d_{G-A}(v)\le a-j-1+|D|-\lfloor e/2\rfloor,\qquad
 d_A(v)\ge1+\lfloor e/2\rfloor .
\end{equation}
Attach these $e$ incidences by Lemma~\ref{attach}. Since $d_A(v)<a$
for $v\in D$, good ends remain. The two sides have equally many
free incidences. While more than one remains on each side, at most
one mark incidence would close a cycle prematurely. Use the last
pair to close the Hamilton cycle.
\end{proof}

\begin{lemma}\label{clique}
Suppose $G$ is path-tough and $N(y)=X$ for each $y\in Y$, where
$m=|Y|\ge1$ and $t=|X|-m\ge1$. In $F=G-(X\cup Y)$ let $D$ consist
of the vertices missing a member of $X$. If $D$ is a clique and
$n(F-D)>t$, then $G$ is Hamiltonian.
\end{lemma}
\begin{proof}
By \eqref{cover}, $\pi(F)+m=\pi(G-X)\le |X|$. Choose a cover
of $F$ by exactly $t$ paths with as few ends in $D$ as possible. Here goodness refers to $X$.
If all ends are good, we obtain a Hamilton cycle by alternating the $t$ paths and the $m$ vertices of
$Y$ with the $t+m$ marks of $X$ in cyclic order.

Otherwise orient a path $P$ towards a bad end $v$.
By the successor argument of Lemma~\ref{join} and completeness of $D$,
the bad vertices on $P$ form a terminal interval. On every other
path both orientations are available, so it is entirely good or
entirely bad. There is a good--good edge since there are more than
$t$ good vertices. Joining $P$ to an entirely bad path and splitting
this edge would improve the cover. Thus $P$ contains all of $D$.

Let $w$ immediately precede $D$ on $P$, if it exists. After any
permitted reordering of $D$, its terminal vertex sees no good vertex
except possibly $w$. This follows from the successor argument, and,
for a good singleton, by joining it to $P$ and splitting a good--good edge.
If $V(P)=D$, all neighbours of $D$ outside $D$ therefore lie in $X$.
By $2$-connectivity we can attach $D$ to two distinct marks, using
distinct vertices of $D$ when $|D|>1$ (otherwise all attachment edges
share an endpoint).

If $w$ exists, we need only one terminal vertex with a neighbour in $X$.
If each vertex of $D$ can be terminal, this follows from $2$-connectivity
at $w$. Otherwise $w$ has a unique neighbour $h$ in $D$ and
$|D|>1$. Every other member can be terminal, so some such member
has a neighbour in $X$ by $2$-connectivity at $h$. In either case,
we can place $P$ between two distinct marks. The other $t-1$ paths
and the $m$ vertices of $Y$ have only good ends, so we can close
the cycle by alternating them with the remaining marks.
\end{proof}

\subsection{Hopping sets}
Starting from an isolated vertex outside a longest cycle, we identify
the vertices that can enter successive exchanges. We shall need the
restrictions this imposes on edges between different segments of the cycle.

Choose an oriented longest cycle $C$ minimizing the number of
components of $G-V(C)$. Suppose $z$ is isolated outside $C$.
Put $r=n-c$. To apply the hopping lemma of Woodall~\cite{Woodall}, put
\[
\begin{gathered}Y_0=\{z\},\quad X_i=N(Y_{i-1}),\quad
 Y_i=\{z\}\cup\big((X_i\cap V(C))^+\cap(X_i\cap V(C))^-\big),\\
 X=\bigcup_{i\ge1}X_i,\quad Y=\bigcup_{i\ge0}Y_i .
\end{gathered}
\]
For $u,v\in V(C)$, we use $u\fv v$ and $u\bv v$ for the two directed arcs of $C$ from $u$ to $v$, taking a single vertex when $u=v$. The signs $+$ and $-$ denote
successors and predecessors on $C$. By Woodall's hopping lemma
in the form of~\cite[Lemma~8, p.~376]{BHJV} (our $Y_i$ includes $z$), we have $X\subseteq V(C)$, $X\cap X^+=\varnothing$
and $X\cap Y=\varnothing$. Thus $Y$ is stable and $N(Y)=X$.

Put $k=|X|$, $m=|Y|$, $s=3k-n+2$. The $k$ paths of $C-X$
include $m-1$ singletons. Denote the other paths by
$L_1,\ldots,L_q$ in cyclic order, with first and last vertices
$\ell_i,r_i$. Put $x_i=\ell_i^-$, $w_i=r_i^+$.
Let $H$ be the subgraph induced by the vertices of these $q$ paths,
and let $\lambda$ count their internal vertices. Since each member of
$Y$ is isolated in $G-X$,
\eqref{cover} gives $m\le k$, whence $q=k-m+1\ge1$. Thus $H$
is nonempty, so $m+1\le\pi(G-X)\le k$. Counting gives
\begin{equation}\label{par}
 q=k-m+1\ge2,\qquad n=r+k+m-1+2q+\lambda,\qquad
 m=s+\lambda+r-1.
\end{equation}
For each \term{cross edge} $\ell_i r_j$ with $i\ne j$, we write
$i\to j$ and call this ordered pair an arc.

Let $A=\{x\in X:Y\subseteq N(x)\}$, $B=X\setminus A$,
$a=|A|$, $b=|B|$. Goodness now refers to $A$.
On a Hamilton path from $x\in X$ to a nonneighbour $v$, the
predecessors of all neighbours of $x$ miss $v$, since otherwise
the path closes to a Hamilton cycle. Those preceding members of
$Y$ lie in $X$. Hence
\begin{equation}\label{pred}
                     d_Y(x)+d_X(v)\le k .
\end{equation}
Put $F=G-(X\cup Y)$. If $h$ of the $2q$ ends are not good and
$v\in V(F)$ misses $x\in A$, count the predecessors of $Y$ and
all good ends. These predecessors lie outside $Y\cup\{v\}$ and
miss $v$, so
\begin{equation}\label{misscount}
 m+2q-h\le n-m-1-d(v),\qquad d(v)\le k-s-1+h.
\end{equation}

We use the following special case of a result of Broersma,
van den Heuvel, Jung and Veldman~\cite[Corollary~10(a)--(b), pp.~378--379]{BHJV}.
In their notation take $A=V(G)$ and $a=z$. Since $C$ is longest,
it admits no extension. Their sets $U$ and $W$ are precisely the
sets of first and last vertices of the nonsingleton paths of $C-X$.

\begin{lemma}\label{ends}
The left ends $\ell_i$ are pairwise nonadjacent, and so are the right ends $r_i$.
\end{lemma}

\begin{lemma}\label{arc}
Suppose $N(z)=X$. For any cross edge $i\to j$, every end or
singleton whose edge to $X$ lies on $\ell_i\fv r_j$ misses both
$x_i$ and $w_j$. In particular, this holds for $r_i,\ell_j$.
If we number the paths after a singleton complete to $X$, then
$i<j$ and $x_i\ne w_j$.
\end{lemma}
\begin{proof}
Close $\ell_i\fv r_j$ by the cross edge and open it at the
specified edge $vf$, $f\in X$. Join $f$ through $z$ to either
end of $w_j\fv x_i$. An edge from $v$ to the other end closes
a longer cycle, even when $x_i=w_j$. Thus the inner arc avoids
any singleton complete to $X$.
\end{proof}

\subsection{The hopping bound}
We prove in Proposition~\ref{bound} that the hopping set has at most
$n/3$ vertices. The first step is to rule out two patterns in which
only one or two marks fail to be adjacent to all of $Y$.

For $y\in Y$ write $e_y=k-d(y)$. Three distinct members of $Y$
satisfy
\begin{equation}\label{deficit}
                       e_u+e_v+e_w\le s .
\end{equation}
Every $x\in B$ has a neighbour in $Y$. By \eqref{pred},
$e_y\ge d_Y(x)$ whenever $x$ misses $y$.

\begin{lemma}\label{singlemark}
For the hopping sets above, if $m\ge3$, neither of the following can occur.
\begin{enumerate}
\item $B=\{b_0\}$ with $d_Y(b_0)=1$.
\item $m=3$, $B=\{b_0,x\}$ and the vertices of $Y$ have
neighbourhoods $X$, $X-\{b_0\}$ and $A$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $z_0$ be the only neighbour of $b_0$ in $Y$ and put
$T=X-\{b_0\}$. We can take $z=z_0$ while preserving $X,Y$.
Indeed, if $z_0$ is on $C$, both its flanking marks entered before
$b_0$, so lie in $T$. Replace $z_0$ by the omitted vertex if
possible. Otherwise, we are in (2): the omitted vertex has neighbourhood $A$ and
$x$ flanks $z_0$. The singleton with neighbourhood $T$ must have
brought in $x$ and has both flanking marks in $A$. Replace that singleton by
the omitted vertex and then $z_0$ by that singleton. The new omitted
vertex sees all of $X$, and the singletons together with it still form $Y$.

Number the paths after a singleton with neighbourhood $T$.
Now $b_0=w_p=x_{p+1}$ for $1\le p<q$. Write $V=r_p$, $U=\ell_{p+1}$.
Using two members of $Y-\{z\}$ gives
\[
 d(v)\ge k-s+2\ \text{in (1)},\qquad d(v)\ge k\ \text{in (2)}
 \qquad(v\in V(F)),
\]
since in (2) $m=s=3$ by \eqref{deficit} and \eqref{par}.
Thus any end $v$ missing a mark in $T$ has $d_H(v)\ge\lambda+2$
by \eqref{pred} and \eqref{par}, so it is incident with a cross edge by Lemma~\ref{ends}.

For every arc $i\to j$ except $p+1\to p$, at least one of
$x_i,w_j$ lies in $T$. By Lemma~\ref{arc} the inner arc cannot pass the
chosen singleton, which sees this mark. Thus $i<j$, and both
$r_i,\ell_j$ miss the mark. Hence an arc enters $i$ and one
leaves $j$. Following arcs in both directions must reach the sole
possible decreasing arc $p+1\to p$, so $p\le i<j\le p+1$.

If $p\to p+1$ occurs, its two boundary marks are distinct and
at least one belongs to $A$. In (2), $U$ misses this mark, so \eqref{pred} gives $d_X(U)\le k-3$
and hence $d_H(U)\ge3$,
impossible since $\lambda=0$. In (1), $U,V$ each see their mate,
all internal vertices and each other. List the internal vertices
of $L_{p+1},L_p$ from $U,V$ towards their mates as $I,J$ respectively.
Replace the two paths, $z$ and $b_0$ by
$z\, b_0\, U\, I\, V\, J\,\ell_p\, r_{p+1}$.
With the $q-2$ remaining paths and $m-1$ singletons this gives
$a$ paths on $(V(C)\cup\{z\})-A$. All ends see $A$ except possibly
$r_{p+1}$, which sees $w_{p+1}\in A$. Alternation gives a longer cycle.

Thus $UV$ is the only possible cross edge, and at least $2q-2$ ends see all of $T$.
By \eqref{misscount}, every vertex of $F$ sees all of $A$.
Here $a\ge2$ since $A$ is the neighbourhood of a member of $Y$.
Apply Lemma~\ref{join} with $D\subseteq B$. In (1) $j\ge m-1$
and $d(b_0)\ge k-s+2$ by the degree-sum bound on $b_0$ and two of its nonneighbours in $Y$. In (2)
$j\ge1$, $d(b_0)\ge k$ similarly, and $d(x)\ge2+2q-2\ge k$.
Both give a contradiction.
\end{proof}

\begin{proposition}\label{bound}
Let $G$ be edge-maximal non-Hamiltonian and path-tough, with
$\sigma_3(G)\ge n-2$. If $C$ minimizes the number of exterior
components over all longest cycles and $z$ is an isolated vertex
outside $C$, then its hopping set satisfies $3|X|\le n$.
\end{proposition}
\begin{proof}
Suppose $s=3k-n+2\ge3$. Then $m\ge s$ by \eqref{par}.

\medskip\noindent\textbf{Case 1. $B=\varnothing$.}
For nonadjacent $u,v$ in $F$, using a member of $Y$ gives
$d(u)+d(v)\ge2k-s$. An end missing a mark and incident with
no cross edge has, by \eqref{pred} and Lemma~\ref{ends},
$d(v)\le k-m+(\lambda+1)+(r-1)=k-s+1$.
If there are arcs, choose the least tail $i$ and largest head $j$
in the order of Lemma~\ref{arc}. Then $r_i,\ell_j$ satisfy this
upper bound and are nonadjacent, a contradiction. Thus there are
no arcs and at most two ends miss marks, necessarily on the same
path. By \eqref{misscount} every vertex of $F$ missing a mark has
degree at most $k-s+1$, so these vertices form a clique. At least
$2q-2=2(k-m)>k-m$ ends are good, contradicting Lemma~\ref{clique}.

\medskip\noindent\textbf{Case 2. $B\ne\varnothing$ and each $x\in B$
misses at least three members of $Y$.}
Then $d_Y(x)\le s/3$ by \eqref{deficit} applied to three nonneighbours of $x$ in $Y$. Counting missing edges and averaging
\eqref{deficit} gives
\[
           b(m-s/3)\le\sum_{y\in Y}e_y\le ms/3,\qquad 2b\le m.
\]
We claim $|N(B)\cap Y|<2b$. Choose a smallest $S\subseteq B$
maximizing $2|S|-|N(S)\cap Y|$. Put $T=B-S$, $Y'=Y-N(S)$.
If $T\ne\varnothing$, then $|N(W)\cap Y'|\ge2|W|$ for
$W\subseteq T$, by comparison with $S\cup W$. Thus Hall's theorem
\cite[Theorem~16.4]{BM} applied to two copies of $T$ assigns two neighbours
in $Y'$ to each member of $T$, all distinct.
If $S\ne\varnothing$, minimality gives $|N(S)\cap Y|\le2|S|-1$,
so $|Y'|\ge m-2|S|+1\ge2|T|+1\ge3$. Otherwise $|Y'|=m$. Hence $3|S|\le s$ by \eqref{deficit}, so $|Y'|>s/3$.
Some $x\in T$ therefore misses $y\in Y'$.

Delete $Y'$ from a Hamilton cycle of $G+xy$. Its $|Y'|$ remaining
paths have ends in $A\cup T$, with at most $2|T|\le|Y'|$ end incidences
in $T$. Thus there are at least as many $(A,A)$-paths as $(T,T)$-paths.
Separate the latter cyclically by the former and insert all mixed
paths directed from $A$ to $T$ after a $(T,T)$-path, or consecutively
if none exists. Each gap now touches at most one $T$ end. Fill such
gaps with assigned neighbours, using different choices at a singleton,
and the rest arbitrarily from $Y'$. This gives a Hamilton cycle in
$G$. Thus $S=B$, proving the claim by minimality.

In particular, $Y_*=Y-N(B)$ is nonempty. If $|Y_*|=1$, then
$m=2b$ and equality holds throughout the incidence bounds, so
$s=m$ and every $e_y$ equals $m/3$ by \eqref{deficit} ($m\ge4$), whereas
$e_y=b$ on $Y_*$. Thus $|Y_*|\ge2$ and
$d(v)\ge k-s+2b\quad(v\notin A\cup Y)$.
Also $a\ge2$ by $2$-connectivity. If $b=1$, the claim gives
Lemma~\ref{singlemark}(1). Thus $b\ge2$.

Let $E$ consist of the ends joined to $A$ along $C$.
We show that all are good. Start traversing $C$ at an edge between $A$ and $Y$,
which exists since $m-1>b$. Suppose $v$ is the first bad right
end in $E$. By \eqref{pred}, $d_H(v)\ge\lambda+2b$.
For a left end $u\in E$ adjacent to $v$, the arc $u\fv v$ contains no
edge $fg$ with $f\in A$ and $g$ good. Indeed, unless $u=v^-$,
close this arc by $vu$ and open it at $fg$. Join $f$ through
$z$ to $v^+$, follow $C$ to $u^-$ and join $u^-$ to $g$,
giving a longer cycle. Hence $u$ precedes $v$, with no intervening
right end of $E$ by the choice of $v$. Between consecutive
edges joining $A$ and $Y$, the ends in $E$ alternate, since each passage through
$A$ there runs from $H$ to $H$. Thus at most one such $u$ exists.
By Lemma~\ref{ends}, $d_H(v)\le\lambda+b+1$, a contradiction
since $b\ge2$. Reverse $C$ for the left ends.

Now at most $2b$ ends are bad, so \eqref{misscount} makes all
of $F$ good. Lemma~\ref{join} applies with $D\subseteq B$ and
$j\ge|Y_*|\ge m-2b+1$, since $a-j+|D|\le k-s+2b-1$.

\medskip\noindent\textbf{Case 3. Some $x\in B$ misses one or two
members of $Y$.}
If $x$ misses only $y$, then $e_y\ge m-1$, so any two other
deficiencies sum to at most one. A mark missing a different
vertex would see only one member of $Y$ and miss at most one
besides $y$. This forces $m=3$ and deficiencies $(2,1,0)$,
excluded by Lemma~\ref{singlemark}(2). Thus each mark in $B$ misses
only $y$, with $m-1\le b\le s$.

If no mark misses just one member of $Y$ and $x$ misses two, then
$2(m-2)\le s\le m$. For $m=3$ each member of $B$ misses two,
so $b=1$ by \eqref{deficit}, contrary to Lemma~\ref{singlemark}(1).
For $m=4$ we have $s=4$ and deficiencies $(2,2,0,0)$.

In both remaining patterns at least two members of $Y$ see all
of $X$ and the others have neighbourhood $A$. We can take
$N(z)=X$, since otherwise a singleton complete to $X$ and flanked by two marks in $A$
must have brought $B$ into $X$, and we interchange it with $z$.

If $m=s$, then $r=1$, $\lambda=0$. Since $\pi(H)\le k-m=q-1$,
there is a cross edge. Take the least tail $i$ and largest head
$j$ as in Case~1. Each of $r_i,\ell_j$ misses two distinct marks
by Lemma~\ref{arc} and sees only its mate in $H$, so has degree at
most $k-1$. For $(2,2,0,0)$ the two deficient vertices force degree
at least $k$ throughout $H$. Otherwise $r_i,\ell_j,y$ have degree
sum at most $3k-2-b<3k-s$, again impossible.

Finally, suppose $m=s+1$. Then $b=s$, $\lambda+r-1=1$. Using $y$ and another
member of $Y$ gives $d(v)\ge k$ throughout $F$. Every mark sees
at least $m-1$ vertices of $Y$. An end $v$ missing a mark therefore
has $d_H(v)\ge m-1-(r-1)=\lambda+s-1\ge\lambda+2$ by \eqref{pred}.
An arc with least tail contradicts this at its right end by
Lemma~\ref{arc}. Thus no arc exists and all ends see all of $X$.

Since $\lambda+r-1=1$, exactly one vertex $v$ of $F$ is not an original end.
Cover $F$ by $t=k-m$ paths minimizing incidences at $v$.
If $v$ is an end, the successor count in Lemma~\ref{join}
gives $d_F(v)\le t$, hence $d_X(v)\ge m$. Attach $y$ to two
distinct marks and any incidences at $v$ to different unused
marks. This is possible since $m\ge4$. All remaining ends see all of $X$,
so complete the cycle as in Lemma~\ref{join}.
\end{proof}

\subsection{Shifting neighbourhoods}
For each component outside a longest cycle, we shall bound the
degrees of the successors of its neighbours on the cycle. These
bounds will exclude components of order at least three when
$n\ge21$ and every two-vertex cut isolates a vertex.

Let $H$ be a component outside an oriented longest cycle $C$.
List the vertices of $S=N(V(H))\cap V(C)=\{x_1,\ldots,x_s\}$ in cyclic
order, with subscripts taken modulo $s$. Call them \term{marks}
and the arcs $x_i\fv x_{i+1}$ \term{gaps}.
Write $L_i$ for the length of the $i$th gap and put
\[
 h=n(H),\quad r=n-c-h,\quad f=h+s-1-\min_{v\in V(H)}d(v),
 \qquad u_i=x_i^+ .
\]
For distinct $i,j$, let $t_{ij}$ be the maximum number of internal vertices on an
$(x_i,x_j)$-path whose interior is nonempty and contained in $H$.
Thus $L_i\ge t_{i,i+1}+1\ge2$. Call $i,j$ compatible if
$t_{ij}\ge2$. Incompatibility means that $x_i,x_j$ have the same
unique neighbour in $H$.

\begin{lemma}\label{lem:outer}
The successors $u_i$ are pairwise nonadjacent and no two see the same
component outside $C$. For a set $I$ of $\ell=2$ or $3$ pairwise
compatible indices,
\begin{equation}\label{shifted}
 \sum_{j\in I}d_{V(C)}(u_j)\le c+(\ell-3)s+\ell,\qquad
 \sum_{j\in I}d(u_j)\le c+r+(\ell-3)s+\ell.
\end{equation}
When $\ell=3$, both upper bounds may be reduced by $g$, where $g$ is the
number of indices $i\notin I$ with $t_{ij}\ge3$ for all $j\in I$.
For any two distinct indices, even incompatible ones, the corresponding
upper bounds are $c$ and $c+r$, respectively.
\end{lemma}
\begin{proof}
The successors miss $H$. A path joining two successors directly
or through another component would lengthen $C$ by joining their
marks through $H$ and deleting the two successor edges. This proves
the first assertion and bounds the exterior contribution by $r$.

In the block $B_i=(x_i^+,\ldots,x_{i+1})$, denote the vertex in
position $p$ by $v_p$. List the rows $A_j=\{p:u_jv_p\in E(G)\}$,
$j\in I$, in the order $i,i-1,\ldots,i-s+1$ modulo $s$, skipping
indices outside $I$. All rows miss $1$. For $j\ne i$,
$p\in A_j$ implies $p\ge t_{ij}+1$, since the cycle
$x_i H x_j\bv v_p u_j\fv x_i$ gains $t_{ij}$ vertices and
omits $p-1$. Here $x_i H x_j$ denotes a longest link through $H$.

If row $a$ precedes row $b$ and $p\in A_a$, $q\in A_b$, $p>q$,
the cycle
$x_a H x_b\bv v_p u_a\fv v_q u_b\fv x_a$
omits just $p-q-1$ vertices of $C$. See Figure~\ref{fig:shifts}. The block lies on
$x_a\fv x_b$ and $q\ge2$, so the arcs are disjoint.
Thus $p-q\notin\{1,2\}$ for compatible rows, and $p-q\ne1$
always. Shifting the rows to the right by $0,\ldots,\ell-1$ positions,
respectively, therefore gives disjoint sets in $[2,L_i+\ell-1]$.
For two arbitrary rows this already gives the bound $c$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1.02cm,y=1cm]
\foreach \a/\b in {0/a,2/b,4/c,6/d,8/e,10/f}
  \coordinate (\b) at (\a,0);
\draw[gone] (a)--(b) (c)--(d) (e)--(f);
\draw[walk] (b)--(c);
\draw[walk] (e)--(d);
\draw[walk] (f) .. controls (10,-2.22) and (0,-2.22) .. (a);
\draw[added] (a) .. controls (0,2.12) and (8,2.12) .. (e);
\draw[added] (d) .. controls (5.55,1.03) and (2.45,1.03) .. (b);
\draw[added] (c) .. controls (4.3,-1.3) and (9.7,-1.3) .. (f);
\node[above,route] at (4,1.57) {through $H$};
\foreach \a/\b/\c in {a/x_a/left,b/u_a/below,c/v_q/above,d/v_p/below,e/x_b/below,f/u_b/right}
  \node[pt,label=\c:$\b$] at (\a) {};
\end{tikzpicture}
\caption{The exchange in Lemma~\ref{lem:outer}. The arrows trace the new cycle.
The dashed portions of $C$ are discarded; the only vertices lost are
the $p-q-1$ vertices strictly between $v_q$ and $v_p$.}
\label{fig:shifts}
\end{figure}

For pairwise compatible rows, we save one position for each $i\notin I$.
Indeed, position $2$ in $B_i$ and the last shifted position in
$B_{i-1}$ cannot both be filled. The rows occur in the same order
in both blocks, so the first and last rows would give the cycle in Figure~\ref{fig:shifts} with $v_2,x_i$ in place of $v_p,v_q$, omitting only $u_i$.
These savings are disjoint.
For the $g$ indices both $2,3$ are empty, and $3$ is not the last
shifted position when $\ell=3$. Summing gives
$\sum_i(L_i+\ell-2)-(s-\ell)=c+(\ell-3)s+\ell$ before the extra saving.
\end{proof}

We record two consequences of these exchanges. If $C$ is longest
subject to containing a specified vertex, independence and the
bound $c$ for two rows still hold, since the relevant exchanges
retain all of $C$. For two compatible rows the saving at $i\notin I$
still holds unless $u_i$ is the specified vertex.

Now let $C$ again be a longest cycle without restriction. If two
distinct gap interiors are joined by a path of length $a\ge1$
internally outside $C$ and avoiding $H$, the distances of its ends
along the gaps from the initial marks $x_i,x_j$ sum to at least
$t_{ij}+1+a$. Indeed, use this path and $x_i H x_j$ with the two complementary
arcs. Reversal gives the same rule at the final marks.

\begin{proposition}\label{outside}
Suppose every two-vertex cut isolates a vertex and $h\ge2$.
Then $s\ge3$, $f\le3$ and $h\le5$. If $h\ge3$, then $n\le20$.
\end{proposition}
\begin{proof}
Two marks would separate $H$ from at least two other vertices.
By $2$-connectivity there is a compatible pair. Choose $z\in V(H)$
of minimum degree in $G$ among the vertices of $H$. For any
compatible pair $i,j$, the triple $\{z,u_i,u_j\}$ is stable, so
\[
 c+r-s-1+f=n-2-d(z)\le d(u_i)+d(u_j)\le c+r-s+2.
\]
Hence $f\le3$. Assume henceforth that $h\ge3$. There is a compatible triple.
Otherwise a repeated singleton neighbourhood $\{a\}$ accounts
for all but at most one mark, or there are two repeated singleton
types and no other marks. In the former case deleting $a$ and the
exceptional mark separates $H-a$ from the rest of $C$, contrary
to the cut hypothesis and \eqref{cover}. In the latter a third
vertex of $H$ misses all $s\ge4$ marks, contrary to $f\le3$.

For every compatible triple, \eqref{shifted} bounds the degree
sum of the three successors above by $c+r+3-g$. Lower bounds are
$n-2$ and $3(c+r-s-1+f)/2$, the latter by summing the three pair
inequalities. Thus with $k=s-f$ we have, also for $h=2$
whenever a compatible triple exists,
\begin{equation}\label{size}
             h+g\le5,\qquad c+r+2g\le3k+9 .
\end{equation}
Suppose, to the contrary, that $n\ge21$. Then
$21\le n\le14+3(k-g)$, so $k\ge g+3$.
For an induced path $uvw$ in $H$, each of $u,w$ sees at least
$k+1$ marks, hence they share at least $k+2-f\ge2$. Take two
common marks and any third mark seeing $w$. These three marks are
pairwise compatible. All remaining marks seeing $u$ contribute to
$g$ via $uvw$, giving $g\ge k-2$, a contradiction.
Since $H$ is connected, it is complete.

Let $m$ be the number of marks seeing at least two vertices of $H$.
Each vertex of $H$ sees at least $k$ marks, so each singleton
type occurs at least $k-m$ times. Thus $k+f\ge m+h(k-m)$ and
$m\ge k-1\ge2$. We can choose a triple compatible with every
remaining mark. Take three nonsingleton marks if possible.
If $m=2$, then $k=3$ and at most four singleton marks represent
at least three types, so take a type occurring once with the
two nonsingleton marks. Since every compatible pair admits a
spanning link through $H$, we have $g=s-3$ and hence $f=0$.

Thus every mark is complete to $H$. By \eqref{cover} two gap
interiors are joined outside $S\cup V(H)$, so the two distance
bounds above give
$(h+1)s+2\le c\le n-h\le s+15,\quad hs\le13$.
Hence $(h,s)=(3,3),(3,4)$ or $(4,3)$. In particular, every vertex
of any exterior component of order at least three with respect to
any longest cycle has degree at most six. This applies to $u_i$ whenever
$L_i=h+1$: replacing the gap interior by a spanning path of $H$
leaves a connected set of $h$ vertices outside another longest cycle.

Since $g=s-3$, the pair lower bound and the triple upper bound
are $n-h-s-1$ and $n-h-s+6$, respectively. Subtracting gives
$d(u_i)\le7$ for each $i$. If $n=h+s+15$, all successors have
degree seven. If $n=h+s+14$, at most one has degree six and
the others have degree seven. Thus all gaps have length at least
$h+2$, except possibly one of length $h+1$ in the second case.
For $(h,s)=(3,4)$ this gives $c>n-3$, a contradiction.
For $(h,s)=(4,3)$ we have $c=n-4$: the gap lengths are $6,6,6$
if $n=22$ and $5,6,6$ in some order if $n=21$. In either case
$d(u_i)=L_i+1$. For $(h,s)=(3,3)$ we have $n=21$, all successors
have degree seven and $5\le L_i\le8$.

In both cases $s=3$ and the triple upper bound is attained in
either orientation. Thus every shifted position is filled and
every vertex outside $C$ and $H$ sees a successor. Only the first
row can fill positions $2,\ldots,h+1$. It follows that in any gap
of length at most six, both ends of its interior $P_i$ see every
nonend. From either end there is a spanning path to each nonend.
Indeed, numbering $P_i$ from $1$ to $q$, to finish at $p\ge3$
use $1,\ldots,p-1,q,q-1,\ldots,p$, and for $p=2$ use
$1,3,\ldots,q,2$.

No such nonend $v$ sees any other interior $P_j$. Otherwise
follow $P_j$ from whichever end is farther from the proposed
neighbour, and traverse $P_i$ from the corresponding end to $v$
as above. If both paths start at their initial ends, join the two
final marks through $H$; otherwise join the initial marks.
Together with the proposed edge and the remaining arcs of $C$,
this gives a cycle gaining $h$ vertices and losing at most three,
since $L_j\le8$. Equality requires $h=3$ and leaves a connected
triple containing an end of $P_j$ of degree seven, impossible.

If $h=3$ and $L_i=5$, take $v$ second in $P_i$. Any vertex outside
$C$ and $H$ adjacent to $v$ also sees some $u_j$. For $j=i$, insert it
between $u_i$ and $v$; for $j\ne i$ use the preceding exchange
ending at $v$ and $u_j$ with no loss. Thus $d(v)\le6$, contradicting
$d(v)+d(z)+d(u_j)\ge19$ for $j\ne i$, since $d(z)=5$ and $d(u_j)=7$.
Hence here too all gaps have length six and $r=0$.

Now every nonend $v$ of $P_i$ has degree at most $L_i+1$.
Using $v,z$ and a successor of minimum degree in the other two
gaps gives the reverse inequality. Hence every nonend sees all
marks. By \eqref{cover} an edge joins two interiors, necessarily
at their ends. Join their spanning paths by this edge, leaving
two nonends as ends of the merged path. Insert this path and
a spanning path of $H$ into the two vacated gaps to obtain a
Hamilton cycle.
\end{proof}

\begin{lemma}\label{twogaplemma}
If $H$ is an edge and $k=s-f$ is the smaller number of marks seen
by its endpoints, then $c\ge3k+f+2$.
\end{lemma}
\begin{proof}
For $f\ge1$ each singleton type occurs at most $f$ times and
cannot occupy all marks. Hence at most $2(f-1)$ gaps have length
two, giving $c\ge3s-2(f-1)$. For $f=0$ all lengths are at least
three. By \eqref{cover} two interiors are joined outside $S\cup
V(H)$, so their lengths sum to at least eight by the two distance
bounds following Lemma~\ref{lem:outer}.
\end{proof}

\subsection{Two neighbourhoods and two-vertex cuts}\label{sec:twocuts}
To control two omitted vertices we compare their neighbourhoods
on a longest cycle and on a spanning path. We then use these counts
after contracting one side of a two-vertex cut.

Let $C$ be a longest cycle subject to containing a given set $Z$
of at most one vertex. For distinct vertices $u,v$ outside $C$,
put $U=N(u)\cap V(C)$, $W=N(v)\cap V(C)$, $p=|U\cup W|$, $t=|U\cap W|$.

\begin{lemma}\label{gap:two}
If $U\cup W$ contains consecutive vertices, then
$n(C)\ge2p+t-2-|Z|$. If also $Z=\varnothing$ and every longest
cycle is dominating, then $n(C)\ge2(p+t)-3$.
\end{lemma}
\begin{proof}
Neither set contains consecutive vertices. Orient a unit gap
from $a\in U$ to $b\in W$. For any other gap from $x\in U$ to
$y\in W$, the cycle $a u x\bv b v y\fv a$ omits just its interior.
Such a gap thus has length at least three unless its interior
meets $Z$, and at least four in the dominating case, since length
three would leave an edge off a longest cycle.
In particular there is at most one unit gap in each direction.
Let $j$ be the number of reverse unit gaps. By inclusion--exclusion
there are at least $t+j$ forward gaps (from $U$ to $W$), since a
reverse unit gap neither starts in $U$ nor ends in $W$. Counting
two edges per gap as a baseline gives
$n(C)\ge2p-1-j+(t+j-1)-|Z|$. In the dominating case replace
$t+j-1$ by $2(t+j-1)$.
\end{proof}

For the path count, let $u,v$ be any two nonadjacent vertices of $G$. On a Hamilton $(u,v)$-path directed from $u$ to $v$,
mark any subsets of $N(u),N(v)$, respectively, with union of
size $p$ and intersection of size $t$. Between consecutive common
marks, take the last $v$-mark strictly before the second common
mark, then the next mark, necessarily a $u$-mark. Their edges to
$v,u$ close a cycle omitting precisely the unmarked vertices
between them. Thus for $Z=\varnothing$ and $R=n-c$,
\begin{equation}\label{pathinterval}
           n-2\ge p+R(t-1).
\end{equation}
Indeed, for $t\ge2$ the $t-1$ intervals have disjoint interiors;
for $t\le1$ the bound is immediate. Replace $R$ by $R+1$
if $R\ge2$ and no longest cycle has a connected exterior, since
the omitted vertices form a subpath. For $|Z|=1$ use $R=n-n(C)$
and consider only longest cycles through the prescribed vertex in
the condition for the stronger bound. At most one omitted subpath
contains that vertex, in which case we count only one vertex for
that subpath.

\begin{lemma}\label{cut:contract}
If a two-vertex cut $\{a,b\}$ isolates no vertex, one component
can be replaced by a vertex $z$ with neighbourhood $\{a,b\}$.
The resulting graph $F$ of order $m<n$ is edge-maximal
non-Hamiltonian and path-tough, with $\sigma_3(F)\ge m-2$.
All old vertices of degree two retain their neighbourhoods,
and $z$ is the only new vertex of degree two.
\end{lemma}
\begin{proof}
There are two components by \eqref{cover}. For one, say $W$,
no $(a,b)$-path has interior exactly $W$, since two such paths
would form a Hamilton cycle. Thus the other component $R$ together
with $a,b$ induces a clique by maximality. Replacing $R$ by $z$
preserves non-Hamiltonicity. Only $a,b$ lose old neighbours, and
both retain degree at least three. A stable triple meets
$abz$ at most once, hence loses at most $|R|-1$ in degree sum,
using any member of $R$ in place of $z$.

For $v\ne z$ take a Hamilton path of $G-v$. At most one interval
in $R$ is internal. Delete terminal intervals in $R$ until only
one interval remains, then contract it. For $F-z$ use a Hamilton
path of $G-b$, which traverses $R,a,W$ up to reversal, replacing
$R$ by $b$.

A Hamilton cycle after adding a missing edge not at $z$ contracts
from $G$ to $F$, since $R$ must form an interval. For a missing
edge $zv$ add $uv$ in $G$ with $u\in R$. A Hamilton cycle now
crosses the cut of $R$ twice or four times. In the first case,
contract $R$. In the second, one of $a,b$, say $a$, has both
cycle neighbours in $R$, so replace the subpath from $v$ through
$R\cup\{a\}$ to $b$ by $vzab$.
\end{proof}

\begin{lemma}\label{cut:pair}
Suppose $F$ satisfies the standing hypotheses, has order $m\ge5$,
and every two-vertex cut of $F$ isolates a vertex. Then $F$ has at most
two vertices of degree two. If there are two, say $z,f$, their
closed neighbourhoods are disjoint and
$R=V(F)\setminus(N[z]\cup N[f])$ contains a nonadjacent pair.
In this case $m\le11$.
\end{lemma}
\begin{proof}
The neighbours of a vertex of degree two are adjacent, since a
Hamilton cycle using the added edge would contain a triangle.
Thus two vertices of degree two cannot be adjacent, as their
common neighbour would separate them from the rest. Nor can they
share a neighbour $x$, since a Hamilton path of $F-x$ would have
them as ends and close through $x$. Three such vertices would
give $m\ge9$ and $\sigma_3(F)\le6<m-2$.

Write $N(z)=\{a,b\}$ and $N(f)=\{d,e\}$. Then $F-\{z,f\}$ is
$3$-connected. Indeed, adding back $z,f$ cannot join components
after a deletion, since their neighbourhoods are cliques.
A separating pair would leave exactly two components in $F$
by \eqref{cover}, one a singleton distinct from $z,f$, giving
a third vertex of degree two.

Suppose $R$ is a clique. By Menger's theorem in the form of~\cite[Remark~4.3]{Bondy}, two
disjoint paths join $\{a,b\}$ to $\{d,e\}$ in $F-\{z,f\}$.
Together with $ab,de$ they give a cycle. Choose such a cycle
as long as possible. If it misses part of $R$, neither joining
path contains consecutive vertices of $R$, by insertion. Hence
each is an edge or has one internal vertex in $R$. On each path
at most one vertex sees the unused clique, since two consecutive
ones would permit insertion and any internal vertex sees the
clique. This contradicts $3$-connectivity. The spanning cycle
now extends through $z,f$, again impossible.

For nonadjacent $u,v\in R$, the stable triples $\{z,f,u\}$ and
$\{z,f,v\}$ give $2(m-6)\le d_F(u)+d_F(v)\le m-1$, as required.
\end{proof}

\begin{proposition}\label{cut:big}
The graph $G$ is $3$-connected if $n\ge21$, or if $n\ge17$
and every two-vertex cut isolates a vertex.
\end{proposition}
\begin{proof}
Suppose there is a two-vertex cut. Repeat Lemma~\ref{cut:contract}
until every two-vertex cut isolates a vertex. The final graph $F$
has order $m\ge5$ and a vertex of degree two. Reversing the
contractions replaces certain degree-two vertices of $F$ by
cliques complete to their two neighbours.

If there are two vertices of degree two in $F$, Lemma~\ref{cut:pair}
gives $m\le11$, so $n\ge21$. Let the cliques replacing them have
orders $1+i,1+j$ with $0\le i\le j$ and $i+j=n-m$. For the
nonadjacent pair $u,v$ in $R$ of that lemma the degrees do not
change. Using a vertex of the smaller clique gives
$m-1\ge d_F(u)+d_F(v)\ge n-2-(2+i)=m-4+j\ge m$.

Thus $F$ has a unique vertex $z$ of degree two. Write
$N_F(z)=\{a,b\}$ and $W=V(F)\setminus\{a,b,z\}$. Degrees in $W$
are unchanged. In $F$ each stable triple in $W$ has degree
sum at least $n-2$, and each nonadjacent pair in $W$ has sum at
least $m-4$ by using $z$.

Take a longest cycle $C$ of $F$ through $z$, oriented through
$b,z,a$, and put $c=n(C)$, $r=m-c$. We have $c\ge4$ by an
$(a,b)$-path through $W$. For a component $H$ outside $C$, define
$h,S,s$ as before. We have $s\ge3$ by the cut condition for
$h\ge2$ and uniqueness of $z$ for $h=1$. At most one successor
is outside $W$, since $z$ is not a mark and $b^-,b$ cannot both
be marks. For two successors $u,v\in W$ the pair bound with a
vertex of $H$ and Lemma~\ref{lem:outer} give
\begin{equation}\label{cut:two}
     2(m-3-s-h)\le d_F(u)+d_F(v)\le m-h .
\end{equation}
Adding a vertex of $H$ gives $n-2\le m+s-1$.
Since $s\le(m-1)/2$, $m\le12$ would force $n\le18$, whereas
any contraction requires $n\ge21$. Thus $m\ge13$.

If $h\ge2$, in some orientation we can take $u,v$ with compatible
marks. Otherwise the eligible marks in each orientation have
the same singleton neighbourhood. The two eligible sets intersect
and cover $S$, since the possible exclusions lie in $\{b^-,b\}$
and $\{a^+,a\}$ respectively, and $c\ge2s\ge6$. This contradicts
$2$-connectivity. For a compatible pair the upper bound in
\eqref{cut:two} drops to $m-h-s+3$, since only the saving at
$z$ may fail. Comparing with $m-4$, with the lower bound in
\eqref{cut:two}, and with $n-2$ after adding a vertex of $H$,
respectively, gives
\[
       s+h\le7,\qquad m\le s+h+9\le16,\qquad n\le m+4\le20 .
\]
If there was no contraction then $n=m\le16$, and otherwise
$n\le20$. This contradicts either hypothesis. Every longest cycle through
$z$ therefore has a stable set of exterior vertices.

If $r\ge2$, for two omitted vertices use the notation of
Lemma~\ref{gap:two}. We have $p+t\ge m-4$. Consecutive marks
would give $p\ge t+2$, hence $p\ge6$ and
$c\ge2p+t-3\ge m-7+p>m-2$. Thus $2p\le c$ and
$t\ge\lceil(m+r)/2\rceil-4\ge4$. Edge-maximality gives a Hamilton
path between the two omitted vertices. The path count
\eqref{pathinterval}, with one exception for $z$, gives
$m-2\ge p+(r+1)(t-2)+1\ge m-5+r(t-2)$,
which is impossible.

Hence $r=1$, and $C$ is a longest cycle of $F$. Every longest cycle
now has just one exterior component. For the omitted vertex $w$ of
$C$, Proposition~\ref{bound} gives $s=d_F(w)\le m/3$.
Each successor in $W$ has degree at least $m-4-s>m/3$, so none
can be omitted by a longest cycle. In the two-row count for
$u,v$ we therefore still save a position at each unselected
mark with successor in $W$, since failure replaces just that
successor by $w$. Hence
$2(m-4-s)\le d_F(u)+d_F(v)\le m-1-(s-3)$.
This gives $m\le s+10\le m/3+10$, so $m\le15$. Adding $w$ gives
$n\le m+4\le19$, again a contradiction.
\end{proof}

\section{Proof for orders at least twenty-one}\label{sec:proof}
In this section, we shall prove Theorem~\ref{main} for $n\ge21$. We first show
that a longest cycle misses just one vertex. We then show that the
spacing of its neighbours on the cycle is incompatible with the
minimum degree condition.

The standing hypotheses of Section~\ref{sec:sketch} remain in force.
\subsection{The number of vertices outside a longest cycle}
We combine the estimates of Section~\ref{sec:prelim} to reduce the
exterior to at most three vertices and determine its form when
three remain.

\begin{corollary}\label{near}
Suppose $n\ge13$, every two-vertex cut isolates a vertex, and
every component outside every longest cycle has order at most
two. Then $c\ge n-3$. In the case of equality, some longest cycle has
an edge and an isolated vertex outside it. If every longest
cycle is dominating, then $c\ge n-2$.
\end{corollary}
\begin{proof}
Fix a longest cycle $C$ and put $R=n-c$.
Suppose first that $R\ge4$ and at least three components lie
outside $C$. By Lemma~\ref{twogaplemma} the smaller degree on any exterior
edge is at most $(c+1)/3$, so three exterior edges would
give a stable triple of degree sum at most $c+1<n-2$. There
are vertices $z,w$ in distinct components with
$D=d_{V(C)}(z)+d_{V(C)}(w)\ge2(c+2)/3$. Indeed, among three isolated
vertices, take the two of largest degree. If there are exactly two
isolated vertices, use them with an endpoint of smaller degree
on an exterior edge to obtain
$D\ge n-2-(c+1)/3$. Otherwise there are two edges and one isolated
vertex. Apply \eqref{triple} to the isolated vertex and an endpoint of
smaller degree on each edge. Discarding one of these endpoints
and counting only neighbours on $C$ gives
$D\ge n-3-(c+1)/3$ since $R=5$.

Put $U=N(z)\cap V(C)$, $W=N(w)\cap V(C)$, $p=|U\cup W|$ and $t=D-p$.
If two marks were consecutive, one would lie in $U\setminus W$
and the other in $W\setminus U$. Thus $p\ge t+2$, and Lemma~\ref{gap:two} would give
$c\ge2p+t-2\ge3D/2-1>c$. Thus $p\le c/2$, and
\eqref{pathinterval} gives
\[
 c+R-2\ge D+(R-1)t-R
 \ge\frac{(R+3)c}{6}+\frac R3.
\]
Hence $(R-3)(c-4)\le0$. But $c\le4$ precludes an exterior edge
by Lemma~\ref{twogaplemma} and $2$-connectivity, and three isolated
vertices would have degree sum at most six.

Suppose $R=4$ and the exterior consists of edges $H_1,H_2$.
For $i=1,2$, let $S_i$ be the mark set of $H_i$, with $s_i=|S_i|\ge3$. Choose an endpoint of $H_i$ of smaller degree and let $k_i$ be the number of marks it sees.
Relabel so that $k=k_1\ge k_2$. At most one successor of $S_1$ sees $H_2$.
Each remaining successor $u$ satisfies
$d_{V(C)}(u)=d(u)\ge c-k_1-k_2$ by applying \eqref{triple} to $u$ and the two chosen endpoints.
Two such successors have degree sum at most $c$, so
$3k+2\le c\le4k$ and $k\ge2$. The marks corresponding to these
successors number at least $s_1-1$ and cannot all have the same
singleton type, since each such type has size
at most $s_1-k$. A compatible pair gives
$2(c-k_1-k_2)\le c-s_1+2\le c-k+2$.
Hence $c=3k+2$, $k_2=k$ and $s_1=s_2=k$ by Lemma~\ref{twogaplemma}.
Three such successors would give $3(k+2)\le c+3$ by
\eqref{shifted}, impossible. Since $s_1=k\ge3$, we have $k=3$ and $c=11$.
Exactly one successor of a mark in $S_1$ lies in $S_2$.
By reversal, the same holds for predecessors.

All marks of $S_2\setminus S_1$ lie in one $S_1$-gap. Otherwise
the length-three link through $H_2$ forces two gaps to have total
length at least twelve by the distance bounds following
Lemma~\ref{lem:outer}. The first and last interior vertices of
this gap lie in $S_2$ and are at distance at least three.
Thus the lengths are $5,3,3$. Write the long gap as
$A v_1v_2v_3v_4 B$ and the third mark as $D$. Then
$S_2=\{v_1,v_4,D\}$, with lengths $3,4,4$. By the same distance
bounds a successor on a short $S_1$-gap can see only $v_3$ in
other interiors. Such an edge would join the interiors of two $S_2$-gaps
of lengths four and three, whose sum is less than eight.
The successor therefore has degree at most $3+1<5$, a contradiction.

It remains to exclude $R=3$ when every longest cycle is
dominating. Choose two omitted vertices of largest degree and define
$D,p,t$ as before. Now $3D\ge2(c+1)$ and $c\ge10$, so
$c<2D-3$. Thus Lemma~\ref{gap:two} precludes consecutive marks,
giving $2p\le c$. The strengthened
count \eqref{pathinterval} gives $c+1\ge p+4(t-1)$, or
$c+8\bigl(3D-2(c+1)\bigr)+9(c-2p)\le14$.
The two bracketed differences are nonnegative integers, hence
both vanish. Thus $c$ is even and $c\equiv2\pmod3$, giving
$c=14$. Equality in the averaging forces all three degrees to
be five. Each pairwise union therefore consists of seven
alternate vertices of $C$. These unions intersect pairwise and hence
coincide, say with $A$. Every member of $A$ sees at least two
omitted vertices, so any two share one. Their successors cannot
be adjacent by Lemma~\ref{lem:outer} applied to that common
neighbour. Thus $G-A$ has ten isolated vertices, contradicting
\eqref{cover}.
\end{proof}

\subsection{An edge and an isolated vertex}
The equality case of Corollary~\ref{near} leaves an edge and an
isolated vertex. Comparing their attachments to the cycle rules
out this configuration for $n\ge21$.

\begin{proposition}\label{rthree}
If $n\ge21$, then $c\ge n-2$.
\end{proposition}
\begin{proof}
By Propositions~\ref{cut:big}, \ref{outside} and
Corollary~\ref{near}, it suffices to exclude a longest cycle
for which $G-V(C)$ consists of an edge $xy$ and an isolated vertex $z$. Thus $c=n-3\ge18$. Label the ends of the edge so that $d(y)\le d(x)$.
Let $S=N(\{x,y\})\cap V(C)$ and $T=N(z)$. Write
$k=d(y)-1,\quad s=|S|=k+f,\quad d=|T|-k,\quad \lambda=c-3k$.
As no exterior component has order three, $C$ minimizes the
number of exterior components among longest cycles. Thus
$|T|\le c/3+1$ by Proposition~\ref{bound} and
$\lambda\ge f+2$ by Lemma~\ref{twogaplemma}.

At most one successor of a mark in $S$ sees $z$.
For the remaining successors, applying \eqref{triple} with $y,z$
together or with $y$ alone gives
\[
       d_{V(C)}(u_i)=d(u_i)\ge k+\lambda-d,\qquad
       d(u_i)+d(u_j)\ge2k+\lambda \quad(i\ne j).
\]
Two such rows have sum at most $c$, so $k\ge c/2-|T|\ge2$.
Each singleton type has size at most $f<s-1$, so a compatible
pair exists. Its sum is at most $c-s+2$, whence $f\le2$ and
$k\ge c-2|T|+f-2\ge f+2$. There are three compatible rows
among these successors. Indeed, discarding repetitions costs
at most $2\max(0,f-1)$ rows, and for $f=0$ the possibility
$s=3$ contradicts $c+1\le3s+9$ in \eqref{size}.
Comparing the triple bound $c+3$ with the three individual
bounds and half the sum of the pair bounds gives
\[
       2\le\lambda\le6,\qquad 2\lambda-3\le3d\le\lambda+3 .
\]
In particular, $k\ge4$, with $k=4$ forcing $(\lambda,d)=(6,3)$.
The possible pairs are
\[
 (\lambda,d)\in\{(2,1),(3,1),(3,2),(4,2),(6,3)\}.
\]

Suppose $S\cup T$ has a unit gap, oriented from $S$ to $T$.
In the proof of Lemma~\ref{gap:two}, use a link through $xy$
whenever the two initial marks are compatible, and a link through
their common neighbour otherwise. Join the final marks through $z$. Every other gap from $S$ to $T$ has length at
least four, except for at most $\max(0,f-1)$ with initial mark
incompatible with the initial mark of the unit gap. Each such
gap has length at least three. As in Lemma~\ref{gap:two}, if
$j$ unit gaps go in the reverse direction, then at least
$|S\cap T|+j$ gaps go from $S$ to $T$. Hence
$c\ge2(s+|T|)-3-\max(0,f-1)\ge4k+2d-3>c$,
by the displayed list and the restriction for $k=4$.

Put $a=|T\setminus S|$. We claim $2(a+f)\le\lambda+1$, which
is immediate for $a=0$ since $f\le2$ and $\lambda\ge f+2$.
Suppose $a>0$ and these vertices occupy $m$ gaps of $S$. Let
$P,Q$ count occupied gaps in which such a vertex is at distance
two from the initial or final mark, respectively. Any two
starts counted by $P$ are incompatible. Otherwise joining them
through $xy$ and the two corresponding vertices through $z$
gains three vertices and loses two. Thus $P,Q\le\max(1,f)$.
Let $D$ count gaps of length two. Then
$D\le2\max(0,f-1),\quad D+P+Q\le m+f+1$.
Indeed, the only possible violation is $f=D=P=Q=m=2$.
Then both repeated types start a length-two gap, so neither
can supply two starts to $P$. An occupied gap with $j$
internal marks of $T$ has length at least $2j+4$ less its
contributions to $P,Q$. Summing gives the claim, since
$c\ge3s+2a+m-D-P-Q\ge3k+2(a+f)-1$.

Finally $t=|T\cap N(y)|\ge k+d-a-f\ge k-1$ by the list,
and $t=k$ if $\lambda=6$. Apply \eqref{pathinterval} on a
Hamilton $(z,y)$-path to the full neighbourhoods $T,N(y)$.
No longest cycle has a connected exterior by Proposition~\ref{outside}.
Thus
$c+1\ge2k+d+1-t+4(t-1), \quad 2k\le\lambda+7-d$.
If $\lambda<6$, then $k\ge5$ whereas the right side is at
most nine. For $\lambda=6$ use $t=k$ to get
$2k\le\lambda+4-d=7$, equally impossible.
\end{proof}

\subsection{Exchanges between two segments}
We derive the restrictions imposed by an exterior path whose
insertion cannot lengthen the cycle. These restrictions will be
used for the two ends of an exterior edge and again in Appendix~\ref{sec:check}.

Let $C$ omit just a path $P$ of order one or two, whose ends
have the same neighbourhood $S$ on $C$. Write $s=|S|$, and call
the vertices in $S$ marks. We use the following condition.
\begin{quote}
$(*)$ There is no cycle using $P$ between two marks that contains
all of $C$ or misses just one vertex of $C$ outside $S$.
\end{quote}
This holds for an exterior edge of a longest cycle. It also holds
for a single omitted vertex $z$ of maximum omitted degree on
an $(n-1)$-cycle in a non-Hamiltonian graph if all its nonneighbours
have larger degree.

Under $(*)$ the gaps have lengths $L_i\ge3$. For an edge $u_iv_j$
joining the interiors of gaps $Au_1\cdots u_{L-1}B$ and
$Fv_1\cdots v_{M-1}D$ in cyclic order,
$APF\bv u_i v_j\fv A$ and its reverse counterpart give
\begin{equation}\label{gappositions}
                     4\le i+j\le L+M-4 .
\end{equation}
The shifts of Lemma~\ref{lem:outer} apply with $r=0$ since each
forbidden exchange loses at most one interior vertex. We also
need a bound for all $s$ rows, with $u_i$ now denoting the successor
of mark $i$.

\begin{lemma}\label{blocks}
For $s\ge3$ under $(*)$, or for $s\ge3$ pairwise compatible marks
of an exterior edge of a longest $(n-2)$-cycle, we have
\[
 \sum_{i=1}^s d(u_i)\le\sum_{i=1}^s
 \big[1+L_i+(s-3)\lfloor L_i/3\rfloor\big].
\]
\end{lemma}
\begin{proof}
In a block of length $L$ only the first row can use position two.
Group the occupied positions from three onwards, starting a new
group at each jump of at least three. Within a group the row
indices are nondecreasing by the forbidden differences in
Lemma~\ref{lem:outer}. Thus $m$ positions supply at most $m+s-1$
entries, with equality only if every row occurs.
For $b$ groups at most $L-2b$ positions occur, so $3b\le L$.
Including position two gives at most $1+L+(s-3)b$ entries.
\end{proof}

\begin{lemma}\label{smalllambda}
Let $G$ be path-tough. Retain the notation above with $s\ge6$,
allowing one exceptional gap of length two whose interior vertex
has all its neighbours in $S$ and at least four there. All other
gaps are ordinary and have length at least three. Require $(*)$
only for cycles omitting nothing from $C$ or one ordinary interior
vertex. Put $\lambda=\sum (L_i-3)$ over the ordinary gaps.

If $\lambda\le3$, then $G$ is Hamiltonian under either of the
following conditions on ordinary interiors.
\begin{enumerate}
\item Every vertex has degree at least $s+1$.
\item Nonadjacent vertices have degree sum at least $2s+\lambda-1$,
and each gap of length three has an interior vertex of degree
at most $s+1$.
\end{enumerate}
In (1) we may take $s\ge5$ if $\lambda\le2$. Without the lower
bound on the exceptional vertex's degree, (1) still yields a
length-three gap whose interior is a component of $G-S$ complete
to $S$.
\end{lemma}
\begin{proof}
Call a gap of length three short and an edge joining the interiors of two distinct ordinary gaps a connection. A connection exists by \eqref{cover},
since otherwise $G-S$ has $s+1$ components. Thus
\eqref{gappositions} gives $\lambda\ge2$ and excludes connections
between short gaps. There are at least $s-1-\lambda\ge2$ short
gaps. Under (2), pair each short interior vertex with a vertex of
degree at most $s+1$ in another short gap. Thus under either
hypothesis each short interior vertex has degree at least $s+\lambda-2$, and at most one short gap contains a vertex
of degree below $s+1$. This can occur only for $\lambda=2$.

Suppose a short gap has a connection. Reversing the orientation if necessary, write this edge as $u_2v_j$.
Then $2\le j\le M-3\le3$. For $j=2$, the cycle
$APF\bv B u_1u_2v_2\fv A$ forbids $u_1B$.
Any connection at $u_1$ must go to $v_h$, $3\le h\le4$, since
only this other gap has length at least five. But replacing
$Au_1u_2B$ by $APB$ and $v_2\fv v_h$ by $v_2u_2u_1v_h$
omits at most one interior vertex. Thus $d(u_1)\le s$.

For $j=3$ we have $M=6$ and $\lambda=3$. By the preceding
paragraph and its reverse all connections meet $v_3$.
Deleting $S\cup\{v_3\}$ forces an edge $v_av_b$, $a\le2$,
$b\ge4$, by \eqref{cover}. For $(a,b)=(1,4)$ use
$APF\bv u_2v_3v_2v_1v_4\fv A$. Otherwise use
$Au_1u_2v_3\fv v_b v_a\bv BPD\fv A$, which misses
$(5-b)+(2-a)\le1$ interior vertices. Both are forbidden.

Consequently every short interior except possibly one is a
component complete to $S$, proving the additional assertion.
There remain $q$ ordinary interiors, $2\le q\le3$, with union
$F_0$. All their vertices have degree at least $s+\lambda-2$,
using a complete short pair in (2). Each sees at least $q$
marks. Indeed, the possible remaining lengths are $(4,4)$,
$(3,4,4)$, $(4,4,4)$, $(3,5)$ and $(4,5)$, since a lone long gap must
have a connection. By \eqref{gappositions} each vertex has
at most $3,3,4,4,5$ neighbours in $F_0$, respectively, and
$s=5$ is allowed only in (1) for $\lambda=2$.

Outside $F_0$, the graph $G-S$ has $s-q+1$ components,
including $P$. Thus \eqref{cover} allows us to cover $F_0$ by
$q-1$ paths, splitting paths if necessary.
By Lemma~\ref{attach}, attach their ends to $S$, with at most
$q-1$ choices forbidden. Attach the exceptional singleton next
if present, with at most $q\le3$ marks forbidden at each step. The components, including
unused marks, now alternate with the remaining paths, all complete
at both ends to $S$, giving a Hamilton cycle.
\end{proof}

\begin{lemma}\label{shortpair}
Let $G$ be path-tough. Assume $(*)$, $c=n(C)=3s+\lambda\ge19$, $s\ge3$ and
$\lambda\ge4$. Suppose that
\begin{equation}\label{gappair}
 d(v)+d(w)\ge2s+\lambda-1
 \qquad(v,w\in V(C)\setminus S,\ v\ne w,\ vw\notin E(G)).
\end{equation}
Then some gap $ApqB$ satisfies
$\min\{d(p),d(q)\}\ge s+1+\lfloor\lambda/3\rfloor$.
\end{lemma}
\begin{proof}
Every triple of successors has degree sum at most $c+3$, so
$3(2s+\lambda-1)\le 2(c+3)$ and $\lambda\le9$. Thus $s\ge4$.
For $\lambda=8$ every triple sum would equal $c+3=3s+11$,
which is impossible: equality of all triple sums on four
successors would force their degrees to be equal, whereas
$3s+11$ is not divisible by three. Write $h=\lfloor\lambda/3\rfloor$.

Suppose the assertion fails. At most one gap is short, since two
short interiors are nonadjacent by \eqref{gappositions} and
$2h<\lambda-1$. For $\lambda\in\{5,7,9\}$ there is no short gap. Indeed,
if one existed, we could orient $C$ so that its first interior
vertex had degree at most $s+h$. Three other successors would then have degree sum at least $3(s+\lambda-1-h)>c+3$.

Let $b$ count the short gaps. Summing \eqref{gappair} and using
Lemma~\ref{blocks} gives
\begin{equation}\label{endtotal}
 s^2+s(\lambda-1)/2\le\sum_i d(u_i)
 \le s^2+s+\lambda+(s-3)\lfloor(\lambda-s+b)/2\rfloor .
\end{equation}
Indeed, every additional unit in $\lfloor L_i/3\rfloor$ above
one costs at least two edges above four in a nonshort gap.
Ignoring the floor gives $\lambda\le s(6-s)+(s-3)b$.
Thus $s\le5$. If $s=4$, then $\lambda\ge7$, so $\lambda=7$
and $b=0$. If $s=5$, we have $\lambda=4,5,6$.
For $\lambda=6$ the pair bound $15$ gives total degree at least $39$
(a minimum $a\le7$ gives $a+4(15-a)\ge39$), whereas
\eqref{endtotal} gives at most $38$.

In all remaining cases every block attains its bound in
Lemma~\ref{blocks}. The possibilities, with multiplicities
written as exponents, are
\[
\begin{array}{c|c|c|c}
 (s,\lambda)&\text{gap lengths}&\text{successor degrees}
   &\sum_i d(u_i)\\ \hline
 (5,4)&3,4^4 &6,7^4&34\\
 (5,5)&4^5   &7^5&35\\
 (4,7)&4^2,5,6\ \text{or}\ 4^3,7&7^4&28
\end{array}
\]
Indeed, in the first row, orient the short gap so its successor
has degree $a\le6$. Then $a+4(13-a)\ge34$. In the other rows
the lower bound is immediate from the pair sums and holds also
in reverse. The pattern $4,5^3$ supplies at most $27$ entries.

In a block of length four or five all positions from three
onwards occur in one group meeting every row, so the first row
uses position three. In a block $Fv_1\cdots v_{M-1}D$ of length
$M=6,7$ there are two groups meeting every row with exactly two
vacancies between them. For $M=6$ they are $\{3\},\{6\}$,
and for $M=7$ they are $\{3\},\{6,7\}$ or $\{3,4\},\{7\}$.

Each length-four interior $u_1u_2u_3$ is therefore a triangle.
Its middle vertex misses every other successor by
\eqref{gappositions}, so $d(u_2)\ge7$ by \eqref{gappair}, using the degree-six successor
of the short gap when $(s,\lambda)=(5,4)$.
Any connection from $u_2$ to another gap of length $M$ ends
at a position $3\le j\le M-3$. Indeed
$APF\bv u_3u_1u_2v_j\fv A$ omits just the first $j-1$
vertices there, and we may reverse.
Thus $u_2$ has at most one connection. Even for $M=7$, seeing
both $v_3,v_4$ is impossible since $u_1$ sees one by block
equality. We could then replace $v_3v_4$ by a path through the
triangle and its old gap by $APB$.

Hence $u_2$ sees every mark and may exchange places with
either end. The same positional restriction therefore holds
for all three vertices. For $s=5$ there is no connection,
contrary to \eqref{cover}. For $s=4$ write $M$ for the largest
length. If $M=6$, then $v_1$ sees only $v_2,v_3$ in its own
interior and requires a connection. Its only possibility is
$w_3$ in the length-five gap $Aw_1w_2w_3w_4B$, by
\eqref{gappositions} and reverse block equality at $M=6$
(which excludes $w_4v_1$). But $w_4w_2$ is present by reverse
equality, giving $APF\bv w_4w_2w_3v_1\fv A$, omitting just $w_1$.

Suppose finally that $M=7$. Figure~\ref{fig:seven} shows the two exchanges. Since $d(u_2)\ge7$, the middle
vertex of a triangle has a connection, say $u_2v_3$ after reversal.
If $v_1v_4\in E(G)$, then
$APF\bv u_3u_1u_2v_3v_2v_1v_4\fv A$ contains all of $C$.
Suppose then that $v_1v_4$ is absent. All other interiors are
triangles whose connections end at $v_3$ or $v_4$, so $v_1$ has no
connection. Both possible group patterns exclude $v_1v_5$. Its only possible neighbours are therefore
$v_2,v_3,v_6$ and the four marks. Since $d(v_1)=7$, it sees both
$v_6$ and $D$. Now
$APF\bv u_3u_1u_2v_3v_4v_5v_6v_1D\fv A$
omits only $v_2$ from $C$, again contrary to $(*)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=.88cm,y=1cm]
\foreach \offset/\i in {0/1,9/2}{
\begin{scope}[xshift=\offset cm]
\foreach \a in {1,...,7} \coordinate (v\a) at (\a,0);
\coordinate (u) at (3,1.13);
\draw[added] (u)--(v3);
\draw[walk] (v4)--(v5);
\draw[walk] (v5)--(v6);
\ifnum\i=1
 \draw[walk] (v3)--(v2);
 \draw[walk] (v2)--(v1);
 \draw[added] (v1) .. controls (1,-1.40) and (4,-1.40) .. (v4);
 \draw[gone] (v3)--(v4);
 \draw[walk] (v6)--(v7);
 \node at (4,-1.49) {(a) $v_1v_4\in E(G)$};
\else
 \draw[gone] (v1)--(v2)--(v3) (v6)--(v7);
 \draw[walk] (v3)--(v4);
 \draw[added] (v6) .. controls (5.7,-.85) and (1.3,-.85) .. (v1);
 \draw[added] (v1) .. controls (1,-1.61) and (7,-1.61) .. (v7);
 \node at (4,-1.67) {(b) $v_1v_4\notin E(G)$};
\fi
\foreach \a in {1,2,4,5,6} \node[pt,label=above:$v_{\a}$] at (v\a) {};
\node[pt,label=below:$v_3$] at (v3) {};
\node[pt,label=above:$D$] at (v7) {};
\node[pt,label=above:$u_2$] at (u) {};
\ifnum\i=2 \draw[black,fill=white,thin] (v2) circle (2pt); \fi
\end{scope}}
\end{tikzpicture}
\caption{The two routes from $u_2$ to $D$ when $M=7$ in Lemma~\ref{shortpair}.
Both follow $APF\bv u_3u_1u_2$ and continue from $D$ to $A$ along $C$.
The second route omits only $v_2$ (open circle).}
\label{fig:seven}
\end{figure}

\subsection{The exterior edge}
We shall show that the two vertices omitted by a longest cycle
of length $n-2$ cannot be adjacent.
To apply the segment estimates, we distinguish marks adjacent
to just one end of the edge from those adjacent to both.

\begin{proposition}\label{domination}
If $n\ge21$, every longest cycle is dominating.
\end{proposition}
\begin{proof}
By Proposition~\ref{rthree} we need only exclude $c=n-2$ with
an exterior edge $xy$. Among all such cycles choose $C$ maximizing
$k=\min\{d(x),d(y)\}-1$, and label the ends so that $d(y)=k+1$.
Put $S=N(\{x,y\})\cap V(C)$ and $s=|S|$. By Proposition~\ref{cut:big},
$s\ge3$. There are $a=s-k$ marks adjacent only to $x$ and
$b=s-d_{V(C)}(x)\le a$ adjacent only to $y$. Put the marks of each
private type in a separate class and each common mark in a class
of its own. Distinct marks are compatible if
they belong to different classes, that is, if they can be joined
by a path with interior $\{x,y\}$. There are at least two classes.

The successors $u_i$ of the marks are pairwise nonadjacent and miss
$x,y$. Thus
\begin{equation}\label{eq:private-pair}
               d(u_i)+d(u_j)\ge c-k-1\qquad(i\ne j)
\end{equation}
by applying \eqref{triple} to $u_i,u_j,y$. For a compatible pair,
\eqref{shifted} gives an upper bound of $c-s+2$, leaving at most
$3-a$ unused positions beyond those already deducted. In particular, $a\le3$.

Suppose there are only two classes. Then $k\le a\le3$ and
$a\ge2$. Choose two consecutive members $\alpha,\beta$ of
the class of marks adjacent only to $x$ and a mark $\gamma$
of the other class outside $\alpha\fv\beta$.
Apply the three shifts of Lemma~\ref{lem:outer}. A difference
of one is forbidden even for incompatible marks, since the exchange through a single exterior vertex
retains all vertices of $C$. Thus an overlap
can occur only in blocks ordered $\alpha,\gamma,\beta$, where
the first and last rows can be incompatible. In these blocks
position two is empty if the index is unselected: the mark then
lies strictly between $\alpha$ and $\beta$ and is compatible with
$\alpha$. In the other blocks the first and
last rows are compatible, so the usual deduction of one position
per unselected block holds throughout.

An overlap at $p$ means that rows $\alpha,\beta$ contain $p,p-2$
before shifting. In the two-row count for $\alpha,\gamma$,
position $p-1$ is empty. Row $\alpha$ cannot contain $p-1$ because
its difference from $p-2$ in row $\beta$ would be one, and row $\gamma$ cannot
contain $p-2$ by compatibility with $\alpha$. These losses are
distinct and lie between $3$ and $L_i-1$, so there are at most
$3-a$ overlaps. Hence
\[
        \tfrac32(c-k-1)\le c+3+(3-a),
        \qquad c\le 3k+15-2a\le18,
\]
a contradiction.

A compatible triple now gives $\tfrac32(c-k-1)\le c+3$.
Thus $\lambda=c-3k\le9$ and $k\ge4$. If $a=0$, condition $(*)$ holds with $P=xy$
and \eqref{gappair} follows by using $y$. The interior of every gap of length three contains a vertex
of degree at most $k+1$: replacing the two interior vertices by
$xy$ leaves them as the ends of an exterior edge, and $k$ is maximal.
For $\lambda\le3$ we have $k\ge6$, so Lemma~\ref{smalllambda}(2)
applies. For $\lambda\ge4$ Lemma~\ref{shortpair} gives a
contradiction.

Let $a>0$. For $\lambda\le3$, Lemma~\ref{twogaplemma} gives $a=1$,
so all marks are compatible and every gap has length three.
The exchange giving \eqref{gappositions} applies because
each pair of marks can be joined through $x$ and $y$ in some order.
Thus no two gap interiors are joined by an edge, and $G-S$ has
$s+1$ components, contrary to \eqref{cover}.

For $\lambda\ge4$, let $T$ be the number of gaps of length three
with compatible boundary marks. In each such gap choose an interior
vertex of degree at most $k+1$, as permitted by the maximality of $k$.
Any two chosen vertices are adjacent by \eqref{triple} applied with
$y$, since $3k+3<c$.
By Lemma~\ref{lem:outer} and its reverse, one is a successor and
the other a predecessor, so their distances
from the two initial marks sum to three, and similarly for the
final marks. By the exchange in \eqref{gappositions} both pairs
of marks are incompatible. If $T\ge2$, these gaps therefore
run from one private type to the other in the same direction.
Each type has at least $T$ runs in the cyclic sequence of marks, so at most $a+b-2T$ gaps have
incompatible boundaries. This gives
$c\ge4s-T-2(a+b-2T)\ge4k+3T>3k+9$.
Thus $T\le1$. With at most $2(a-1)$ incompatible gaps we get
$c\ge4s-T-4(a-1)=4k+4-T$, so $\lambda\ge7$.
Every mark lies in a compatible triple. Subtracting its upper
bound \eqref{shifted} from two bounds \eqref{eq:private-pair}
gives
$d(u_i)\ge2(c-k-1)-(c+3)=k+\lambda-5\ge k+2$.
The same bound holds for predecessors, so $T=0$ and
$\lambda\ge8$.

Now $\lceil3(c-k-1)/2\rceil=c+3$. Thus every compatible
triple fills shifted position three in each of its own blocks,
since the only positions that can be deducted are the second and the
last ($L_i+2$). Only the first row can fill position three,
since the second row misses position two by compatibility and
the third misses position one. Hence $L_i\ge3$ for all $i$. Since $T=0$, only gaps with
incompatible boundary marks can have length three. Consequently
$c\ge4s-2(a-1),\quad 4\le k\le7-2a$.
Thus $a=1$, $s=k+1$ and all gaps have length at least four
with $c-4s\le1$. By \eqref{eq:private-pair} and
Lemma~\ref{blocks},
\[
 s(k+7/2)\le s(c-k-1)/2\le\sum_i d(u_i)
 \le s(s+2)+1=s(k+3)+1,
\]
impossible since $s\ge5$.
\end{proof}

\subsection{Two isolated vertices}
We now exclude two isolated vertices outside a longest cycle.
The argument also applies at orders $13$ through $20$, once
domination has been established.

\begin{proposition}\label{nearfull}
Suppose that $n\ge13$, that every two-vertex cut isolates a vertex,
and that every longest cycle is dominating. Then $c=n-1$.
\end{proposition}
\begin{proof}
By Corollary~\ref{near}, it suffices to exclude $c=n-2$.
Choose such a cycle $C$ maximizing the sum of the
degrees of the omitted vertices $z,w$. Put
\[
   U=N(z),\quad W=N(w),\quad k=|U|\ge \ell=|W|,\quad
   p=|U\cup W|,\quad t=|U\cap W| .
\]
Every longest cycle has exactly two exterior components, so
Proposition~\ref{bound} gives $k\le\lfloor n/3\rfloor$. The gap
argument of Lemma~\ref{gap:two} and the Hamilton path count
\eqref{pathinterval} give
\begin{align}
 c&\ge2(k+\ell)-3&&\text{if $U\cup W$ contains consecutive vertices},\label{unit2}\\
 c&\ge p+3(t-1)=k+\ell+2t-3 .\label{blocks2}
\end{align}
For $t\le1$, \eqref{blocks2} follows from $p\le c$. Otherwise
each of the $t-1$ intervals on a Hamilton $(z,w)$-path contains
a run of at least three unmarked vertices: a run of just two
between the marks used in \eqref{pathinterval} would leave an
edge outside a longest cycle.

\medskip\noindent\textbf{Case 1. $2k+\ell<c$.}
No vertex $v\in V(C)\setminus U$ can be omitted in place of $z$
with $w$ still outside. Otherwise $vw$ is absent by domination,
and $d(v)\ge c-k-\ell>k$ by \eqref{triple}, contrary to the choice of $C$.
Thus every gap of $U$ has length at least three, since $z$ could
replace the interior vertex of a gap of length two. Write
$x_1,\ldots,x_k$ for the elements of $U$ in order and $u_i=x_i^+$.
At most one $u_i$ sees $w$, since two could be joined through $w$
and their predecessors through $z$.

In fact, $c\ge3k+2$. By \eqref{cover} two gap interiors are
joined by an edge or a path through $w$, since $z$ is isolated
in $G-U$. If the two gap lengths sum to at most seven, then,
in one orientation, the distances of the two ends of this link
from the initial marks sum to at most three. Join those marks
through $z$ and use the link and the two complementary arcs.
The resulting cycle loses at most one interior vertex and gains
at least $z$, impossible by the preceding paragraph.

The successors are pairwise nonadjacent. No $u_i$ sees $u_j^+$ for $j\ne i$,
since deleting the vertex $u_j$ and the edge $x_i u_i$ from $C$
and adding the path $x_i z x_j$ and the edge $u_i u_j^+$
would omit $u_j$ instead of $z$. If $k=2$, take $u_i$ missing $w$
and choose a vertex in $\{u_j,u_j^+\}$ missing $w$ in the other gap;
$w$ cannot see consecutive vertices of $C$.
The two chosen vertices are nonadjacent and both have degree at
least $c-4$, whereas their degree sum is at most $n-1=c+1$ and $c\ge11$.

For $h=2,3$, any $h$ successors missing $w$ give
$h(c-k-\ell)\le\sum d(u_i)\le c+(h-3)k+h$.
The lower bound follows from \eqref{triple} with $z,w$. For the
upper bound, use the shifts in the proof of Lemma~\ref{lem:outer}
with $z$ alone. A collision, or the failure of a saving at an
unselected block, would insert $z$ while omitting at most one
vertex outside $U$ from $C$, which we have ruled out. With three such successors
this gives $c\le3k+1$. Hence $k=3$, and two successors force
$c\le k+2\ell+2\le11$. Thus $c=11$ and $k=\ell=3$.

Without a unit gap from $U$ to $W$, all three successors
would miss $w$, contrary to the triple bound. Since $k=\ell$, the
same argument forces a unit gap from $W$ to $U$. Hence $t\le1$, since $t=2$ would require
the same two exclusive marks to follow each other in both
directions. All other gaps of $U\cup W$ have length at least
three by the spacing in each set and Lemma~\ref{gap:two}.
The two gaps at a common mark have length at least four.
It follows that $c\ge2+3(4-t)+2t\ge13$, a contradiction.

\medskip\noindent\textbf{Case 2. $2k+\ell\ge c$.}
Then $k=\lfloor n/3\rfloor\ge4$ and
$0\le j=k-\ell\le\epsilon=3k-c\le2$. Let $X_z,Y_z$ and $X_w,Y_w$
be the hopping sets on $C$. Proposition~\ref{bound} gives
$X_z=U$ and $|X_w\setminus W|\le j$.

Call the vertices of $U\cup W$ marks. A singleton of
$C-(U\cup W)$ is pure if both flanking marks belong to $U$
or both to $W$, and mixed otherwise. Let $a$ be the number of pure singletons and $h$ the number of
unit gaps. Put $\eta=1$ if $j=0$
and $\eta=0$ otherwise. If $h>0$, then \eqref{unit2} gives
$2j-\epsilon\ge k-3\ge1$, whence $j=\epsilon>0$. In this last case $c=2k+\ell$ and $\ell\ge3$,
so $h\le1$, since two unit gaps give $c\ge2(k+\ell)-2$
by the proof of Lemma~\ref{gap:two}. In particular
$2t\ge k-2j+\epsilon-h>0$, since $c\ge2p-h$, and $t<k$
by \eqref{blocks2}.

At most $c-2p+h$ gaps have length at least three. At most
$2(\ell-t)-h-\eta$ singletons are mixed, counting incidences
at marks of $W\setminus U$ and subtracting the unit gaps.
For $j=0$ the common marks interrupt the cyclic sequence of
the $2(\ell-t)$ exclusive marks, giving the extra deduction.
Consequently
\begin{equation}\label{pure-count}
 a\ge p-h-(c-2p+h)-[2(\ell-t)-h-\eta]
   = k-t+\epsilon-j-h+\eta .
\end{equation}

Every pure singleton flanked by $U$ has all neighbours in $U$.
A pure singleton flanked by $W$ has all its neighbours in $X_w$
and degree at most $\ell$, since it can replace $w$. Its existence
requires $k+2\ell\ge c$, or $2j\le\epsilon$, by \eqref{triple} with $z,w$. Thus at most $j$ pure singletons
have unmarked neighbours. Indeed, such singletons require
$(\epsilon,j)=(2,1)$, and for the unique possible
$x\in X_w\setminus(U\cup W)$, \eqref{pred} applied to $xw$
gives $d_{Y_w}(x)\le |X_w|-\ell\le1$.

If $h=0$, then the $3(t-1)$ unmarked vertices counted in
\eqref{blocks2} each have an unmarked neighbour along the
Hamilton path. Hence
\[
 k-t+\epsilon-j+\eta\le a\le c-p-3(t-1)+j,
 \qquad t\le3-2\epsilon+3j-\eta .
\]
Together with $2t\ge k-2j+\epsilon$ this excludes $j<\epsilon$
(for $\epsilon=2$ we have $k\ge5$). When $j=\epsilon=0$ it
forces $k=4,t=2$.

We are left with $j=\epsilon$, so $c=2k+\ell$. Every pure singleton
flanked by $U$ is complete to $U$ by the degree sum with $z,w$.
Applying \eqref{pred} to $xw$ for $x\in U\setminus W$ bounds
their number by $k-t-1$, since $d_U(w)=t$ and $z\in Y_z$
is also adjacent to $x$. For $j=0$ the same holds on the other
side, so $a\le2$, whereas \eqref{pure-count} gives $a\ge3$.
For $j>0$, no pure singleton is flanked by $W$, since then
$2j>\epsilon$. Thus
\eqref{pure-count} forces $h=1$ with equality throughout.
All gaps have length at most three and every incidence at
$W\setminus U$ outside the unit gap belongs to a mixed singleton.
Orient the unit gap from $U$ to $W$. A gap ending at a common
mark cannot start in $U$, since its length would be at least
four by Lemma~\ref{gap:two}. It cannot start in $W\setminus U$
either, as its ending mark precludes a mixed singleton.
\end{proof}

\subsection{Singletons on a cycle of order \texorpdfstring{$n-1$}{n minus one}}
\label{sec:hopnew}
We shall rule out singleton components of $C-X$ under the hypothesis
that $N(y)=X$ for every $y\in Y$. We shall see in the proof of
Theorem~\ref{main} that the minimum degree condition forces this equality.

Suppose that $c=n-1$, $n\ge17$ and $C$ omits $z$. Return to the
hopping sets of Section~\ref{sec:prelim}, with $k=|X|$,
$m=|Y|$ and $K=\lfloor n/3\rfloor$. We may have $k>d(z)$.
By \eqref{par},
$s=3k-n+2,\quad t=k-m=q-1,\quad \lambda=m-s$.
Let $M$ be the set of all internal vertices of the paths $L_i$.
Thus $|M|=\lambda$. Call $L_i$ short if it has two vertices and long
otherwise. Recall that $\pi(H)\le t$ and $q\ge2$. We write $i\to j$
for a cross edge $\ell_i r_j$.
We first record how a cross edge changes the omitted vertex
and which further edges this exchange forbids.

If $i\to j$ and $L_i$ is short, we can omit $r_i$ instead of $z$.
Indeed, delete the vertex $r_i$ and the edge $r_jw_j$ from $C$,
and add $\ell_i r_j$. This leaves a path from $w_i$ to $w_j$ on $V(C)\setminus\{r_i\}$
with the original cycle edges at every singleton of $C-X$.
In the notation of~\cite[Lemma~9(a), p.~377]{BHJV}, take
$A=V(G)\setminus\{r_i\}$, $a=z$ and $D=V(G)$. The path is a hopping
path: its ends lie in $X$, it covers $A\cap V(C)$, and the two
neighbours on the path of each singleton in $Y_h$ belong to $X_h$.
Hence $C$ has an $(A,D)$-extension. This cycle contains all of $A$
and omits $r_i$, since $G$ is non-Hamiltonian. Reversal gives the
corresponding assertion for $\ell_j$ when $L_j$ is short.

If $L_j=u_0u_1\cdots u_p r_j$, with $u_0=\ell_j$ and $p\ge1$,
and $i\ne j$, then
\begin{equation}\label{hh:local}
 r_ju_a\in E(G)\ \Longrightarrow\ r_i u_{a+1}\notin E(G)
 \qquad(0\le a<p).
\end{equation}
In fact, the two edges would give a path
$w_i\fv u_a\, r_j\bv u_{a+1}\,r_i\bv w_j$
on $V(C)$, retaining both cycle edges at each singleton of $C-X$.
This is a hopping path with $A=V(G)$, contrary to~\cite[Lemma~9(a)]{BHJV}.
In particular, $\lambda\le1$ forces a cross edge. For $\lambda=0$ this follows
from $\pi(H)\le q-1$. For $\lambda=1$, in the absence of cross edges,
deleting the unique internal vertex from $H$ leaves $q+1$ components
unless the long path has adjacent ends. In the former case,
$\pi(H)\ge(q+1)-1=q$. In the latter, \eqref{hh:local} in both
directions forbids every edge in $H$ from the long path to any short
path, again giving $\pi(H)\ge q$.

Whenever $N(z)=X$ and $k=K$, we also have
\begin{equation}\label{hh:rotate}
 r_i u_p\in E(G)\ \Longrightarrow\ r_jw_i\notin E(G).
\end{equation}
Otherwise $r_i u_p\bv w_i\,r_j\fv r_i$ omits $z$, and $r_j$
lies between two members of $X$ but sees $u_p\notin X$.
The new hopping set has size greater than $K$, contrary to
Proposition~\ref{bound}. More generally, when $N(z)=X$, this argument
applies whenever no longest cycle omitting $z$ has a larger hopping set.

For $N(z)=X$ and $i\to j$, the ends
\begin{equation}\label{hh:inner}
 r_i,\ell_{i+1},r_{i+1},\ldots,r_{j-1},\ell_j
\end{equation}
in cyclic order miss both $x_i$ and $w_j$ by Lemma~\ref{arc}.
Moreover, if $L_j$ is long, then $r_i$ misses
$r_j^-$. To see this, take the Hamilton path
$w_j\fv x_i\,z\,w_i\fv r_j\,\ell_i\fv r_i$.
If $r_i$ saw $r_j^-$, replacing $r_j^-r_j$ by the two edges
$r_j^-r_i$ and $w_jr_j$ would give a Hamilton cycle.
All these assertions have counterparts obtained by reversing $C$.

\begin{lemma}\label{hh:complete}
Let $z$ be of maximum degree among vertices that can be omitted by
a longest cycle. Suppose $k=d(z)=K\ge5+s$ and
$N(y)=X$ for all $y\in Y$. Then $m=1$.
\end{lemma}
\begin{proof}
Suppose that $m\ge2$. Since $k=K$, \eqref{hh:rotate} holds.
For any $v\in V(H)$, the vertex $v$ and any two members of $Y$
form a stable triple. Hence
\begin{equation}\label{hh:deg}
                d(v)\ge k-s=t+\lambda\qquad(v\in V(H)).
\end{equation}
An end $v$ missing a member of $X$ has $d_X(v)\le t$ by \eqref{pred},
so $d_H(v)\ge \lambda$.

Call the $2q$ ends $\ell_i,r_i$ original ends. Such an end is good
if it sees all of $X$, and bad otherwise.

We first show that there is a cross edge. Suppose otherwise.
By the observation following \eqref{hh:local}, $\lambda\ge2$.
By Lemma~\ref{ends}, an original end sees no other original end
except possibly its mate.
Some original end is bad, since otherwise Lemma~\ref{join}
applies with $A=X$, $j\ge m$ and $|D|\le \lambda$.
Each bad end $v$ therefore misses at most one vertex of
$M\cup\{v'\}$, where $v'$ is its mate.

Every original end outside a long path misses an internal vertex of
that path. Indeed, if $r_i$ sees all the internal vertices of $L_j$,
then $r_j$ is bad by \eqref{hh:rotate} and misses $\ell_j$ and
all but the last internal vertex of $L_j$ by \eqref{hh:local}.
Thus $L_j$ has just one internal vertex and $r_j$ sees all of $M$.
Repeating the argument with $r_j$ shows that every long path has
just one internal vertex and nonadjacent ends. Then $H-M$ has
$q+\lambda$ components, whereas deleting $M$ from a cover of $H$ by
$t=q-1$ paths leaves at most $t+\lambda$ paths.

Consider any cover of $H$ by $t$ paths. If all its ends see at
least $t$ marks, they have the same $t$ neighbours in $X$.
Indeed, otherwise Lemma~\ref{attach} allows us to attach all $2t$
ends to $X$. This leaves $k-t=m$ paths, counting unused marks
as trivial paths, with all ends in $X$. Alternating these paths
with the vertices of $Y$ gives a Hamilton cycle.

Suppose that all original ends see at least $t$ marks. Among all
covers of $H$ by $t$ paths, choose one minimizing the number $e$ of
end incidences in $M$. This cover has an original end, and none of
its original ends is good. Indeed, the successor count \eqref{endcount}
with $t$ paths, $M$ in place of $D$ and
$d(v)\ge t+|M|$ gives $d_X(v)\ge1+\lfloor e/2\rfloor$ for every
end in $M$. Attach those ends first. If they are all the ends,
or if we can leave a good end until last, Lemma~\ref{attach} again
allows all $2t$ attachments, a contradiction.

Suppose that some short path has a bad end, say $r_i$ after reversing
$C$ if necessary. Since $r_i$ misses at most one vertex of $M$ but
misses a vertex on each long path, there is just one long path,
say $\ell u_1\cdots u_{\lambda} r$. Each short end sees at least $t$ marks
by \eqref{hh:deg}, since it misses an internal vertex.
Write $u_0=\ell$. The end $r_i$ misses exactly one $u_h$ in $M$,
so $N_H(r)\subseteq\{u_{h-1},u_{\lambda}\}$ by \eqref{hh:local}.
If $h<\lambda$, then $r$ is bad by \eqref{hh:rotate}, so $\lambda=2$, $h=1$
and we merge the two paths into $r\ell u_1u_2r_i\ell_i$.
If $h=\lambda$, then $\ell r$ is absent and every original end sees
at least $t$ marks. Thus $\ell$ cannot be a leaf of $H$, since
it would then be good and an end in every cover, contrary to the
choice of the minimizing cover. Choose an edge $\ell u_a$ with
$a\ge2$ and merge the paths into
$r u_{\lambda}\cdots u_a\,\ell u_1\cdots u_{a-1}r_i\ell_i$.
In either merger $r$ sees at least $t$ marks, since
$d_H(r)\le2\le \lambda$. The ends of the resulting cover are $r$ and
all short ends except $r_i$. By Lemma~\ref{attach} they have
the same $t$ neighbours in $X$.
Hence $r$ is bad,
giving $\lambda=2$ and $t=k-s-2\ge3$. All short ends are now bad.
Repeating the argument first with a different short right end
and then with a short left end shows that all original ends have
the same $t$ neighbours in $X$. This is impossible since the $q=t+1$
marks $x_1,\ldots,x_q$ are distinct.

Thus every short end is good. Let $g$ be the number of paths $L_i$
with two good ends. For a bad end $v$ missing $x\in X$, direct
a Hamilton path from $x$ to $v$. Mark the vertices of $Y$ and
the earlier of the two ends of each of these $g$ paths.
All see $x$, so their predecessors miss $v$ by the exchange
proving \eqref{pred}. These $m+g$ predecessors lie in $X\cup M$, since
the only possible predecessor among original ends would be the
mate, which comes later. As $v$ has at most one neighbour outside
$X\cup M$, we obtain
$m+g\le k+\lambda-(d(v)-1)\le m+1$.
Thus $g\le1$.

There are at most two long paths, since a bad end misses an
internal vertex of every other long path. If two paths have bad
ends, each such end sees its mate and misses just one vertex
of $M$, on the other long path. Take a bad $r_i$ and write
the other path as $\ell_j u_1\cdots u_p r_j$. Then $r_i$ misses
$u_1$ by \eqref{hh:local}. If $p>1$, it sees $u_p$, so $r_j$
is bad by \eqref{hh:rotate} and sees $u_1$. Now $r_i$ also misses
$u_2$, impossible. Interchanging the paths and reversing if
necessary gives $\lambda=2$, hence $t\ge3$. This leaves at least two
paths with two good ends, contrary to $g\le1$.

Consequently $q=2$, with all bad ends on one path, say $L_i$.
Since $t=1$ and every original end sees at least one mark,
the minimizing cover above gives a Hamilton path of $H$ ending
at a bad original end $v$, say $v=r_i$ up to reversal. In fact, no
Hamilton path of $H$ can have a good original end. Otherwise
its opposite end must miss all marks, and so has at least $\lambda+1$
neighbours in $H$. Orient the path towards that end. Replacing the
edge from any neighbour to its successor by the edge from that
neighbour to the terminal vertex makes the successor an end.
Since $|M|=\lambda$, one such successor lies outside $M$. The resulting
path has a good end and another end seeing a mark, so both ends can
be attached to distinct marks, a contradiction.

Orient the chosen path towards $v$. Each maximal string of good
original ends starts just after a vertex of $M$ missed by $v$,
by the same exchange. Indeed a bad original end preceding a
good one would have to be its mate and hence be $v$ itself.
Since $v$ misses at most one vertex of $M$, there is just one
such string. It has length two: it includes both ends of the other
path $L_j$, and consecutive original ends must be mates. Thus both
ends of $L_i$ are bad.
If $L_j$ is long, $v$ misses its first and last internal vertices
by \eqref{hh:local} and \eqref{hh:rotate}, so these coincide.
Neither good end sees any internal vertex of $L_i$, by
\eqref{hh:local} in both directions since both bad ends see
each other and every internal vertex of $L_i$.
If $L_j$ is short, write $L_i=u_0u_1\cdots u_{\lambda} v$.
An edge from $f\in V(L_j)$ to $u_h$ with $1\le h\le \lambda$ forces $v$
to miss $u_{h-1}$,
since otherwise $u_0\cdots u_{h-1}v u_{\lambda}\cdots u_h f$
followed by the mate of $f$ is a Hamilton path with a good end.
In either case, the consecutive good ends together have at most one
neighbour outside their pair in $H$. They cannot both be internal
on the chosen path, a contradiction.

We now derive a contradiction from the existence of a cross edge.
Number the paths after a singleton. Each arc $i\to j$ has $i<j$
and no intervening singleton by Lemma~\ref{arc}. Close the inner
arc by the cross edge and the outer arc through $z$. Let $S$ consist
of the marks joined to $Y$ by edges of the outer cycle.
Every end $v$ in \eqref{hh:inner} misses $S$. Indeed, let $vf$
be its edge to a mark on the inner cycle and let $xy$ be an edge
of the outer cycle with $x\in S$ and $y\in Y$. If $vx\in E(G)$,
replacing $vf$ and $xy$ by $vx$ and $fy$ joins the two cycles (Figure~\ref{fig:join}).
Unless $(i,j)=(1,q)$, the $2m$ cycle edges at $Y$ form a linear
forest on $S\cup Y$, giving $|S|\ge m+1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\coordinate (v) at (0,.59); \coordinate (f) at (4,.59);
\coordinate (x) at (0,-.59); \coordinate (y) at (4,-.59);
\draw[walk] (f) .. controls (4,1.89) and (0,1.89) .. (v);
\draw[walk] (x) .. controls (0,-1.89) and (4,-1.89) .. (y);
\draw[gone] (v)--(f) (x)--(y);
\draw[added] (v)--(x);
\draw[added] (y)--(f);
\foreach \a/\b/\c in {v/v/left,f/f/right,x/x/left,y/y/right}
  \node[pt,label=\c:$\b$] at (\a) {};
\node at (2,1.01) {inner cycle};
\node at (2,-1.01) {outer cycle};
\node[anchor=west,align=left] at (5.0,0) {$v\in V(H),\quad f\in X$\\[3pt]
$x\in S,\quad y\in Y$\\[6pt]
$fy\in E(G)$ since $N(y)=X$.};
\end{tikzpicture}
\caption{Joining the two cycles in Lemma~\ref{hh:complete}.
If $vx$ were present, we could delete $vf$ and $xy$ and use
$vx$ and $fy$ to obtain a Hamilton cycle.}
\label{fig:join}
\end{figure}

If an arc other than $1\to q$ exists, extend it to a directed
path from a source $a$ to a sink $b$. The first and last arcs of this path
are different from $1\to q$. Hence $r_a,\ell_b$ each miss at
least $m+1$ marks and have at most $\lambda+1$ neighbours in $H$.
By \eqref{hh:deg} each has degree $k-s$ and sees its mate and
all of $M$. Since $\{r_a,\ell_b,z\}$ is stable,
$2(k-s)+k\ge n-2=3k-s$, so $s\le0$.
If $L_a$ were long then $\ell_a r_a$ and the reverse of
\eqref{hh:local} would force $\ell_b$ to miss the last internal
vertex of $L_a$. Similarly $L_b$ is short. For the first arc $a\to j$,
delete $r_a$ and $r_jw_j$ from $C$ and add $\ell_a r_j$ and
$w_a z w_j$. This gives a longest cycle $C'$ omitting $r_a$.
Thus $k-s=d(r_a)\le k$ by maximality of $d(z)$, whence $s=0$.

For this arc $|S|=m+1$ and $r_a$ sees all marks outside $S$.
The path $L_j$ is short, since otherwise $r_a$ misses $r_j^-$.
As $n=3k+2$ and $d(r_a)=k$, Proposition~\ref{bound} gives
$X'=N(r_a)$ for the hopping set of $C'$.
If a vertex $v$ of $H$ is flanked on $C'$ by neighbours of $r_a$,
then $N(v)\subseteq X'$ by the definition of the hopping set.
Since $d(v)\ge k$ by \eqref{hh:deg}, we have $N(v)=N(r_a)$.
Each long $L_h$ remains intact with its boundary marks and has just
one internal vertex, since two consecutive vertices of $M$ would
allow insertion of $r_a$ into $C'$. Neither end of $L_h$ can have
the same neighbourhood as $r_a$.
Indeed, $\ell_h$ misses $\ell_a$, and $\ell_a r_h$ would give an
arc forcing $r_a$ to miss the internal vertex of $L_h$.
Hence $x_h,w_h\in S$, since $r_a$ sees every vertex of $M$ and
every mark outside $S$. Each long path therefore lies on the outer
cycle and uses two incidences at $S$ outside $Y$. Only
$2|S|-2m=2$ such incidences exist, whereas there are $\lambda=m\ge2$
long paths.

The sole arc is therefore $1\to q$. Now $|S|=m$ and $T=X\setminus S$
consists of $w_1,\ldots,w_{q-1}$. By \eqref{hh:deg}, each inner
end $v$ misses at most one vertex of $M\cup T\cup\{v'\}$, where
$v'$ is its mate. If we can omit a single $w_h\in T$ from
$\ell_1\fv r_q$ while retaining both ends and all other vertices,
we obtain a Hamilton cycle. Indeed, we can join $r_q$ to $\ell_1$
by a path whose internal vertices alternate between $S\cup\{w_h\}$
and $Y$, starting at $w_q$ and ending at $x_1$.

Suppose $L_q$ is long. Each $r_h$ with $h<q$ misses $r_q^-$,
by the exchange following \eqref{hh:inner} on the Hamilton path
$w_q\fv x_1\,z\,w_h\fv r_q\,\ell_1\fv r_h$.
Thus each sees its mate and all other internal vertices. If
$q\ge3$, \eqref{hh:local} precludes any other long path by using
a second right end before $q$. If both paths are long and $q=2$,
then $\lambda=k-1-s\ge4$, so up to reversal write
$L_1=\ell_1u_1\cdots u_p r_1$ with $p\ge2$.
By reversal $\ell_2$ misses $u_1$ and sees $u_p$.
Replace $L_1w_1\ell_2$ by $\ell_1 r_1u_1\cdots u_p\ell_2$.
If only $L_q=\ell_q u_1\cdots u_{\lambda} r_q$ is long and $\lambda\ge2$,
then $r_{q-1}$ sees $u_1$, so $\ell_q$ misses $r_q$ by
\eqref{hh:local} and sees all of $M$. Replace $r_{q-1}w_{q-1}L_q$
by $r_{q-1}u_1\ell_q u_2\cdots u_{\lambda}r_q$.
If $\lambda=1$, then $s=m-1>0$ and $q\ge5$. The two ends $r_1,r_2$
both have degree $k-s$, contradicting $\sigma_3(G)\ge n-2$ for the stable
triple $\{r_1,r_2,z\}$. Reversal also
excludes a long $L_1$.

For any long $L_h=u_0u_1\cdots u_p r_h$ with $u_0=\ell_h$,
$1<h<q$, the end $r_h$ sees at least $p-1$ of
$u_0,\ldots,u_{p-1}$. By \eqref{hh:local}, $r_{h-1}$ misses
at least $p-1$ internal vertices, so $p\le2$. For $p=2$,
replace $r_{h-1}w_{h-1}L_h$ by
$r_{h-1}u_2u_1u_0r_h$ if $u_0r_h$ is present, and by
$r_{h-1}u_1u_0u_2r_h$ otherwise. Indeed, in the first case
$r_{h-1}$ misses $u_1$ by \eqref{hh:local} and thus sees $u_2$.
In the second case $r_h$ sees $u_1$, so $r_{h-1}$ misses $u_2$
and sees $u_1$, while $u_0$ misses $r_h$ and therefore sees $u_2$.

Thus each long path has just one internal vertex. If one has
adjacent ends, every other right end before $q$ misses its
internal vertex, so sees its own mate. A second long path
would force $r_1$ to miss two internal vertices. With just one,
$s=m-1>0$ and $q\ge5$, so two of those other right ends again
contradict the degree sum with $z$.

Finally, delete $T\cup M$. Besides $2\lambda$ isolated ends of long paths
and $q-\lambda-2$ separate edges, there is the path $r_1\ell_1r_q\ell_q$,
to which $S\cup Y$ attaches only at $\ell_1$ and $r_q$. A spanning
path of this last component would have to run from $r_1$ to
$\ell_q$, traversing $S\cup Y$ from $S$ to $S$. This is impossible
since $Y$ is stable and $|S|=|Y|$. Thus
$\pi(G-(T\cup M))\ge 2\lambda+(q-\lambda-2)+2=q+\lambda>|T\cup M|$,
contrary to \eqref{cover}.
\end{proof}
\subsection{A single cross edge}\label{sec:onearc}
We treat the case in which only one edge joins a left end to a
right end of a different segment. Deleting all but one mark lets
us handle the configurations with and without a singleton together.

\begin{lemma}\label{onearc}
Suppose that $X=N(z)$, $k=K$, and $C-X$ consists of $e\in\{0,1\}$
singletons, one three-vertex path and otherwise two-vertex paths.
Suppose the sole cross edge joins $V=r_p$ to $U=\ell_{p+1}$
across the mark $b=w_p=x_{p+1}$. Put $A=X\setminus\{b\}$.
Assume that the singleton, if present, has neighbourhood $A$ and that either
\begin{enumerate}
\item $e=1$ and all original ends have degree at least $k$, or
\item $e=0$ and, if the long path meets the cross edge,
orienting $C$ so that $L_{p+1}$ is long gives
$N(\ell_p)=A\cup\{V\}$.
\end{enumerate}
Then $G$ is Hamiltonian.
\end{lemma}
\begin{proof}
Let $F$ be obtained from $G-A$ by deleting the singleton, if present.
Since the singleton is isolated in $G-A$ when it occurs,
\eqref{cover} gives $\pi(F)=\pi(G-A)-e\le |A|-e=q-1$. By \eqref{hh:inner}, $b$ sees no original
ends except $U,V$. In $F$ the vertex $z$ sees just $b$.
Write $L_d=\ell_d h r_d$. If $\ell_dr_d$ is present, $h$ misses
all short paths by \eqref{hh:local} and its reverse. It also
misses $b$. Otherwise bypass $b$ by $VU$ and replace the long gap
by $x_d z b h\ell_d r_d w_d$ if $d\notin\{p,p+1\}$. For $d=p+1$
use $V U r_d h b z w_d$ in place of $V b U h r_d w_d$.
Both operations give Hamilton cycles, and reversal treats $d=p$.

If $d\notin\{p,p+1\}$, then $F-h$ contains $q-3$ separate
edges, a component on $V(L_p)\cup V(L_{p+1})\cup\{b,z\}$ with three leaves, and
the two ends of $L_d$. If these ends are nonadjacent, then
$\pi(F-h)\ge(q-3)+2+2=q+1$, whereas deleting $h$ from a minimum
path cover gives $\pi(F-h)\le\pi(F)+1\le q$. If they
are adjacent, $L_d$ is a separate triangle in $F$ by the preceding
paragraph, so $\pi(F)\ge q$, again impossible.

Reversing $C$ if necessary, take $d=p+1$ and put $P=\ell_p$, $R=r_d$.
If $UR$ is present, $F$ has $q-2$ isolated edges, so a single path
must cover all remaining vertices. Its ends must be the leaves
$P$ and $z$. This is impossible since $U$ is the only neighbour
of $\{h,R\}$ outside this set in $F$. Hence $UR$ is absent.

We claim that $P$ sees all of $A$. For $e=0$ this is assumed. For
$e=1$, replacing $x_p P V b U h$ by $x_p z b V U h$ omits $P$,
so $d(P)=k$ by Proposition~\ref{bound}. If $Ph$ were present,
$U$ would be flanked by neighbours of $P$ and adjacent to $b\notin N(P)$,
so the hopping set of $P$ would have size at least $k+1$,
contrary to the same bound. Thus $N(P)=A\cup\{V\}$ in both cases.
Every right end other than $V$ has degree at least $k$: for $e=0$,
it forms a stable triple with $z,P$, and $n-2=3k$.
In particular, $R$ sees all of $A$, since its only neighbour
outside $A$ is $h$. For $j\notin\{p,p+1\}$ we have $w_j\in A$,
so \eqref{hh:rotate} gives $r_jh\notin E(G)$. Thus each such $r_j$
also sees all of $A$.

Some $\ell_j$ with $j\notin\{p,p+1\}$ sees $h$, since otherwise
$F$ would have $q-2$ isolated edges and a component with three
leaves $P,R,z$, contrary to $\pi(F)\le q-1$.
Take the paths
\[
 P V U b z,\qquad r_j\ell_j h R,\qquad
 \ell_s r_s\quad(s\notin\{p,p+1,j\}).
\]
Restore the singleton if present and alternate these paths with
the $q-1+e$ vertices of $A$, putting $x_s$ immediately before
each path $\ell_s r_s$ in the last group. All other ends see every
vertex of $A$, so this gives a Hamilton cycle.
\end{proof}

\subsection{The case with no singleton}\label{sec:nosingle}
We now consider cycles on which all gaps have length three, with the possible exception of one gap of length four. We show that the remaining cross edges
force the configuration of Lemma~\ref{onearc} or yield a shorter gap
on another longest cycle.

\begin{lemma}\label{lem:nosingle}
Under the standing hypotheses, suppose that $n\ge17$ and $c(G)=n-1$.
Put $k=\max\{d(v):G-v\text{ is Hamiltonian}\}$ and $\lambda=n-1-3k$.
If $k\ge5$ and $\lambda\in\{0,1\}$, then there is a vertex $z$ attaining
this maximum such that two neighbours of $z$ are at distance two
on a Hamilton cycle of $G-z$.
\end{lemma}
\begin{proof}
Suppose otherwise. Since $n=3k+1+\lambda$, we have $k=K$.
For every maximizing $z$ and every Hamilton cycle
$C$ of $G-z$, consecutive marks in $X=N(z)$ are at distance at least
three. Thus, with $D=k-1$ and indices modulo $k$, we may write
\[
 C=x_0 \ell_0 [h] r_0 x_1 \ell_1 r_1 \cdots x_D \ell_D r_D x_0,
 \qquad X=\{x_0,\ldots,x_D\}.
\]
A gap of length three is ordinary. If $\lambda=1$, gap $0$ has length four and contains $h$; otherwise $h$ is absent.
The left ends $\ell_i$ are pairwise nonadjacent, as are the right ends $r_i$,
by Lemma~\ref{lem:outer} applied to $z$ in both orientations. Using $z$ also gives
\[
 d(u)+d(v)\ge 2k+\lambda-1
 \qquad(u,v\in V(C)\setminus X,\ uv\notin E(G),\ u\ne v).
\]
Write $i\to j$ for $\ell_ir_j\in E(G)$ with $i\ne j$.
As no two marks are at distance two, the hopping set is exactly
$X=N(z)$. The exchanges of Section~\ref{sec:hopnew} therefore apply.
Since $\lambda\le1$, there is an arc by the observation following
\eqref{hh:local}. Hence \eqref{hh:inner} holds with $w_j=x_{j+1}$,
and, by \eqref{hh:local} and \eqref{hh:rotate}, for $s\ne0$,
\[
 hr_s\in E(G)\ \Longrightarrow\
 \ell_0r_0,r_0x_{s+1}\notin E(G)
\]
when $h$ is present. We use these facts in both orientations.

For $i\to j$ with $i$ ordinary, the cycle
$C'=x_i\bv x_{j+1}\,z\,x_{i+1}\fv r_j\,\ell_i\,x_i$
omits $r_i$, so $d(r_i)\le k$. At equality its neighbours on $C'$
have the prescribed spacing, starting from $x_{i+1}$ and $\ell_i$.
Since there is at most one gap of length four, any subpath of
$C'$ of length divisible by three with both ends in $N(r_i)$
consists solely of gaps of length three. In particular, for $\lambda=0$ at equality
\begin{equation}\label{ns:period}
 N(r_i)=\{x_{i+1},\ldots,x_j\}\cup\{\ell_{j+1},\ldots,\ell_i\}
\end{equation}
in cyclic order.

Call $i\to i-1$ backward. Whenever \eqref{ns:period} holds for
a backward arc, it excludes every other backward arc $s\to s-1$.
Indeed, if $s\ne i,i+1$, then $r_i$ would miss $x_s$ by
\eqref{hh:inner}; if $s=i+1$, then $r_i$ would see $\ell_{i+1}$.
Both conclusions contradict \eqref{ns:period}.

\smallskip\noindent
\emph{Suppose $\lambda=0$.}
Let $E$ consist of tails $i$ with $d(r_i)<k$ and heads $j$ with
$d(\ell_j)<k$. There is at most one of each by the degree sum.
At each index outside $E$, at most one arc starts and at most one
ends, by \eqref{ns:period} and its reverse. Every arc incident with
such an index is backward.
Indeed a nonbackward arc starting at $i\notin E$ forces $i-1\to i$,
which by reversal of \eqref{ns:period} forces $k-2$ arcs starting
at $i$. The same argument applies to incoming arcs.

If $E$ consists of a tail $a$ and a distinct head $b$, the degree
sum forces $b\to a$. Then \eqref{ns:period} at $b$ excludes $a\to b$.
Thus an arc leaving $a$ and one entering $b$ are distinct backward
arcs, each incident with an index outside $E$, which is impossible.
Hence $|E|\le1$. Every arc now has an end outside $E$, so it is
backward and satisfies \eqref{ns:period} in one of the two
orientations. Thus there is exactly one arc.

\smallskip\noindent
\emph{Suppose $\lambda=1$.}
We claim that $d(r_i)=k$ for every ordinary tail $i$. Otherwise all
other right ends have degree at least $k+1$, so there is no other
ordinary tail. Each ordinary head $t$ has $d(\ell_t)\le k$ by reversal,
so $\ell_tr_i$ is an edge. If $t\ne i$, then $t\to i$ is an arc
with another ordinary tail, a contradiction. Hence $t=i$, and the only arcs are $i\to0$ and
possibly $0\to i$. Without the latter, $d(\ell_0)\ge k+1$ since
$\ell_0$ misses $r_i$. It misses $x_i,x_1$ by \eqref{hh:inner}, so
$i=1$ and $\ell_0r_0$ is present. But then $r_2$ misses $x_1,h$,
giving $d(r_2)\le k$. With both arcs, each $r_s$ for $s\ne0,i$
misses a mark by \eqref{hh:inner}, so it must see $h$.
Then $r_0$ misses $\ell_0$ and $k-2$ marks $x_{s+1}$, giving
$d(r_0)\le4$. Both alternatives are impossible.

Call $i\to j$ forward if $1\le i<j\le D$.
For such an arc, $r_i$ sees $x_{i+1},\ldots,x_j$ since the section
of $C'$ from $x_{i+1}$ to $\ell_i$ has length $3(j-i)$. If $i\to j'$ with $i<j'<j$, then \eqref{hh:inner} forces
$r_i$ to miss $x_{j'+1}$, a contradiction. Each index therefore
starts at most one forward arc and receives at most one by
reversal, which takes $i\to j$ to $-j\to-i$ modulo $k$.
Hence
$i\to j,\quad 0\le j<i\le D\quad\Longrightarrow\quad i-j\le2$,
since the section of $C'$ from $\ell_i$ through $z$ to $x_{i+1}$ has
length $3(i-j)$ in this case. Its intermediate neighbours of $r_i$
are $\ell_{i-1},\ldots,\ell_{j+1}$, so every intermediate index sends
a forward arc to $i$.

If a forward arc has $j<D$, read $C'$ backwards from $x_{i+1}$.
Successive neighbours of $r_i$ must include $\ell_{j+1},\ldots,\ell_D$,
since a fourth step at any stage would reach a right end.
Thus $D\to i$, forcing $i=D-2$, $j=D-1$ and $D-1\to D$.
The latter reverses to $1\to2$, which would force $1=D-2$,
contrary to $D\ge4$. By reversal only $1\to D$ remains possible.

For $1\to D$, the section of $C'$ still to be marked for $r_1$ is
$\ell_1\,x_1\,r_0\,h\,\ell_0\,x_0\,z\,x_2$.
Its intermediate mark must be $h$, since $0\to1$ reverses to the
forbidden $D\to0$. Now $C'$ also omits a maximizing vertex.
Its marks in order are $h,x_2,\ldots,x_D,\ell_1$, with first and last
gaps $h \ell_0 x_0 z x_2$ and $\ell_1 x_1 r_0 h$.
The edge $x_1z$ gives $D\to0$ on this cycle, again impossible.
Thus there is no forward arc. An arc $i\to i-2$ with $2\le i\le D$ would force the forward arc
$i-1\to i$. Applying the same argument after reversal to arcs
starting at $0$, we conclude that all arcs are backward.

Take $i\to i-1$ with $i\ne0$, reversing if necessary.
Among left ends other than $\ell_i$, only $\ell_{i+1}$ could see $r_i$,
but it is next to the known neighbour $x_{i+1}$ on $C'$.
On the section of $C'$ from $x_{i+1}$ to $\ell_i$, the four-step
gap must therefore start at $x_0$. If it started earlier, it would end at a
left end other than $\ell_i$; if it started later, the three steps from
$x_0$ would reach $r_0$. Thus \eqref{ns:period} holds for this backward
arc, proving uniqueness.

\smallskip\noindent
The only remaining possibility is a unique backward arc. Write it $i\to i-1$, taking $i\ne0$ by reversal if $h$ is present.
Put $A=X\setminus\{x_i\}$. By \eqref{hh:inner} the only ends seen
by $x_i$ are $\ell_i,r_{i-1}$. For $\lambda=0$, $G-A$ consists of
$k-2$ separate edges and a component with three leaves
$z,r_i,\ell_{i-1}$, contradicting \eqref{cover}.

For $\lambda=1$, apply Lemma~\ref{onearc}(2). Indeed, if the
exceptional gap meets this edge, orient so that $i=1$.
Then \eqref{ns:period} gives $N(r_1)=A\cup\{\ell_1\}$, precisely
the required neighbourhood on reversing orientation.
\end{proof}

\subsection{Completion of the minimum-degree argument}
We use the minimum degree to show that every longest cycle satisfies
the hypothesis of Lemma~\ref{hh:complete}. Its conclusion will
contradict Lemma~\ref{lem:nosingle}.

\begin{proof}[Proof of Theorem~\ref{main} for $n\ge21$]
\renewcommand{\qedsymbol}{$\blacksquare$}
Suppose the theorem fails for some $n\ge21$, and choose a counterexample $G$ of order $n$ with as many edges as possible.
Adding an edge preserves path-toughness and the minimum degree
bound. Hence $G$ is edge-maximal non-Hamiltonian and satisfies
the standing hypotheses by \eqref{triple}.
By Propositions~\ref{cut:big}, \ref{domination} and~\ref{nearfull},
we have $c=n-1$.

Let $C$ be any longest cycle, with omitted vertex $z$. Since the
exterior has just one vertex, Proposition~\ref{bound} applies. Put
$k=\lfloor n/3\rfloor$. Since $d(z)\ge\lceil(n-2)/3\rceil=k$,
we have $k\le d(z)\le |X|\le k$. In particular, every vertex that
can be omitted by a longest cycle has degree $k$.
For $y\in Y$, the inclusion $N(y)\subseteq X$
and $d(y)\ge k$ give $N(y)=X$. In the notation of Section~\ref{sec:hopnew}, we have $s=3k-n+2\in\{0,1,2\}$ and $k\ge7\ge5+s$. By Lemma~\ref{hh:complete}, $Y=\{z\}$.
Consequently consecutive neighbours of $z$ on $C$ are at distance
at least three. This holds for every choice of $C$.

It follows that $3k\le n-1$, so $\lambda=n-1-3k$ is either zero
or one.
Lemma~\ref{lem:nosingle} now gives a longest cycle on which two
neighbours of the omitted vertex are at distance two, a contradiction.
\end{proof}

\appendix
\section{Orders at most twenty}\label{sec:check}
In this section, we shall verify the remaining cases by computer. For $3\le n\le12$,
we generate adjacency matrices. For $13\le n\le20$, we first prescribe
a longest cycle and the vertices outside it.

Since contraction at a two-vertex cut need not preserve the minimum
degree condition, we use only the bound on the degree sum of a stable
triple in \eqref{triple}. The searches use the programs supplied with the paper.
\begin{proposition}\label{full}
Let $G$ be a path-tough graph of order $3\le n\le20$ satisfying
$\sigma_3(G)\ge n-2$. Then $G$ is Hamiltonian or isomorphic to the Petersen graph.
\end{proposition}
\subsection{Orders at most twelve}
We enumerate edge-maximal non-Hamiltonian graphs subject to the
path-toughness and degree-sum conditions and identify the only graph
that survives.

\begin{proposition}\label{small:result}
The Petersen graph is the only edge-maximal non-Hamiltonian
path-tough graph $G$ of order $3\le n\le12$ with $\sigma_3(G)\ge n-2$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
We describe the exhaustive search implemented in \texttt{fast.cpp}.
By Zamfirescu's criterion~\cite[Proposition~3.3]{Z17}
(see also~\cite[Lemma~2]{GNZ}), an edge-maximal non-Hamiltonian
graph is path-tough if and only if it has no universal vertex.
By $2$-connectivity and the degree-sum bound at a nonedge,
we need consider only $2\le\delta(G)\le\lfloor(n-1)/2\rfloor$.

For each possible minimum degree, complete the rows of the
adjacency matrix in order of nondecreasing degree. Vertices
still to be processed are grouped according to their vectors of
adjacencies to the processed vertices, with the earliest entry most
significant. Permuting vertices within a class preserves all earlier rows.
It therefore suffices to try one representative of each class as
the next vertex. For its neighbours in each class of the remaining
vertices we try all initial segments, including the empty set. For equal degrees we prefer the largest
adjacency vector and then the lexicographically largest vector of
neighbour counts, with the classes ordered by decreasing adjacency vector. To test for
a violation of the latter rule, compare tied vertices using the
partition at the earlier step. Their mutual edge cancels. A strict
advantage for the later vertex in the first differing class
excludes the branch. Each graph admits this successive choice of
rows. The code may retain extra ties.

The graph of required edges and the graph of possible edges
bound every completion. The bounds on vertex degrees are updated
by counting required and possible neighbours and using the row
order, the degree sum at a nonedge and the lower bound on the degree sum of a
stable triple. In particular, an undecided pair is forced
to be adjacent if the current bounds rule out a nonedge.
For two nonadjacent vertices $u,v$ whose rows are complete, let
$a=|N(u)\cap N(v)|$ and $b=|V(G)\setminus(N[u]\cup N[v])|$.
List the degrees in the completed graph $G$ of the $b$ common nonneighbours as
$d_1\le\cdots\le d_b$ and set $h=\max\{1,a-1\}$. The $0$-dual
closure theorem of Ainouche and Christofides \cite{AC}, in the
form given by Broersma and Schiermeyer~\cite[Theorem~1.4, p.~38]{BS}, applies
since $G$ is $2$-connected by \eqref{cover}. If $d_i\ge b+2$
for every $h\le i\le b$, then $G$ is Hamiltonian if and only if
$G+uv$ is Hamiltonian. Edge-maximal non-Hamiltonicity precludes
this, even when the index range is empty. Hence $h\le b$ and
$d_h\le b+1$, so at least $h$ common nonneighbours must have
degree at most $b+1$.
If fewer than $h$ of them have a current lower bound of at most $b+1$,
we discard the branch. If exactly $h$ do, we impose the upper
bound $b+1$ on each of them.

A Hamilton cycle of required edges rules out a branch. Once at least
half the rows are complete, we also forbid any undecided edge that
would close a Hamilton path of required edges. The possible edges must permit a Hamilton path
between the ends of each fixed nonedge. If the graph of possible
edges itself has no Hamilton cycle, it is the only possible
edge-maximal completion and the conditions are tested directly.
The cycle test grows a linear forest by joining ends of different
paths and tries all partners of a chosen end. For a spanning
path with prescribed ends it starts with an artificial edge
between them and tests for a cycle containing that edge.

The sole candidate has order ten. Its outer pentagon is $(0,1,4,6,2)$.
The respective neighbours of these vertices on the inside are
$(3,5,8,9,7)$, and two vertices in this list are adjacent if and
only if their indices are at cyclic distance two. This is the Petersen graph. The separate
program \texttt{Audit.cpp} compares the cycle and prescribed-end
path tests with subset dynamic programming on all graphs of
orders three through six and on $2{,}000$ sampled graphs of each
order seven through eleven. All $916{,}032$ comparisons agree.
This last test checks the path and cycle routines only.
\end{proof}

In a proper spanning subgraph of the Petersen graph, the ends of a
deleted edge have degree at most two. Together with any common
nonneighbour they form a stable triple of degree sum at most
$2+2+3=7<10-2$. Since adding edges preserves path-toughness and
cannot decrease $\sigma_3$, Proposition~\ref{small:result} proves
Proposition~\ref{full} for $3\le n\le12$.

\subsection{Reduction to prescribed cycles}
For orders $13$ through $20$, we first remove nontrivial two-vertex
cuts by minimality. We then list the possible attachments of an
exterior component to a prescribed longest cycle.

\begin{lemma}\label{lem:outer-cut}
Let $G$ be a counterexample to Proposition~\ref{full} of minimum
order and, subject to this, with the most edges. Then every
two-vertex cut of $G$ isolates a vertex.
\end{lemma}
\begin{proof}
By Proposition~\ref{small:result} and the observation following its proof, $n\ge13$. The graph is edge-maximal
non-Hamiltonian, since both hypotheses persist under addition
of edges. Apply Lemma~\ref{cut:contract} to a cut that does
not isolate a vertex. The resulting graph is non-Hamiltonian and
still satisfies both hypotheses. Its vertex of degree two rules
out the Petersen graph, contradicting minimality.
\end{proof}
\begin{proposition}\label{enum:edge}
Let $G$ be edge-maximal non-Hamiltonian and path-tough with
$13\le n\le20$ and $\sigma_3(G)\ge n-2$. Suppose each two-vertex
cut isolates a vertex. No longest cycle has a component of order
at least three outside it. Neither an edge alone nor an edge and
one isolated vertex can be the entire exterior of a longest cycle.
\end{proposition}
We now describe the two enumerations used to prove
Proposition~\ref{enum:edge}. We assume its hypotheses throughout.
Let $C$ be a longest cycle of length $c$,
$R=n-c$, $K=\lfloor n/3\rfloor$. By Proposition~\ref{cut:big}
the lower bound on the minimum degree is three for $n\ge17$ and
two otherwise. An upper bound on each degree is $n-2$, by the
observation in the proof of Proposition~\ref{small:result}.

\medskip\noindent\emph{A component of order at least two.}
The program \texttt{out.cpp} labels the cycle in order, starting
at an attachment. First consider an exterior component $H$ of order
$h\ge3$. By Proposition~\ref{outside}, $h\le5$. As before, let $S=N(V(H))\cap V(C)$ and $s=|S|$. For each $h$, use
all $0\le r=R-h\le n-h-6$, since there are at least three attachments
and they are nonconsecutive. The remaining $r$ vertices have no neighbours in
$H$; their other adjacencies are initially unrestricted. We enumerate
the connected graphs $H$ up to isomorphism by taking the least binary
encoding of the strict lower triangle of each adjacency matrix over
all vertex orderings. For each $3\le s\le c/2$, we try every ordered
list of $s$ nonempty subsets of $V(H)$ as the neighbourhoods in $H$
of the marks.
A search through simple paths of $H$ gives $t_{ij}$ for each pair.
We require $f\le3$ and at least one compatible triple. By
\eqref{size}, we may also require
$h+g\le5,\quad n-h+3f+2g\le3s+9$
for each such triple.
All gap lists of sum $c$ with $L_i\ge t_{i,i+1}+1$ are tried.
Up to rotations and reflections, we retain the lexicographically
least gap list and, subject to that, the least list of neighbourhoods.
We discard a configuration if no two gap interiors can be joined
even by a single edge under the distance bounds following
Lemma~\ref{lem:outer}. Indeed, a longer link between the interiors
would only strengthen these bounds, whereas \eqref{cover} requires
some two interiors to be joined in $G-(S\cup V(H))$. No configuration survives the tests of Section~\ref{sec:tests}.

We then take $h=2$, first with $r=1$ and then with $r=0$. The same tests apply except that
a compatible triple is no longer required. We impose Lemma~\ref{twogaplemma}.
For $r=1$, the preceding search excludes a connected exterior of
order three. Hence $C$ minimizes the number of exterior components
among longest cycles, and Proposition~\ref{bound} bounds the degree
of the isolated exterior vertex by $K$.
Again there are no survivors. These are precisely the exclusions
in Proposition~\ref{enum:edge}.

\subsection{Reductions for a single omitted vertex}
For $n\in\{17,19,20\}$ we shall exclude the case in which an
omitted vertex has degree $K=\lfloor n/3\rfloor$ before the search begins.
Throughout the next three lemmas we use the notation of
Section~\ref{sec:hopnew} and assume that $n\ge17$ and $c=n-1$.

\begin{lemma}\label{hh:three}
Suppose $d(z)=k=K\ge5+s$ and $s\in\{0,1\}$. Then $m\le2$.
\end{lemma}
\begin{proof}
Suppose $m\ge3$. By Proposition~\ref{bound}, $z$ has maximum degree
among the vertices that can be omitted. By Lemma~\ref{hh:complete},
some $y\in Y$ misses a mark $x$. Applying \eqref{deficit} to $y$
and any two other members of $Y$ gives $e_y=1$, and all the other
members of $Y$ see every mark. Thus $d_Y(x)\ge2$, contrary to
\eqref{pred}, which gives $d_Y(x)\le e_y$.
\end{proof}

Now suppose $k=d(z)=K\ge5+s$, $Y=\{z,y\}$ and $b=k-d(y)>0$.
Applying the degree-sum condition to $z,y,v$ gives
\begin{equation}\label{hh:incomplete}
                    d(v)\ge k-s+b\qquad(v\in V(H)).
\end{equation}
If $s=1$, then $\lambda=1$. Hence there is a cross edge, and at least
one of its two paths is short. Reversing $C$ if necessary, take
$i\to j$ with $L_i$ short. The exchange in Section~\ref{sec:hopnew}
omits $r_i$ instead of $z$, so Proposition~\ref{bound} and
\eqref{hh:incomplete} give $k\ge d(r_i)\ge k-1+b$. Thus $b=1$ and
$d(r_i)=k$.

Suppose two neighbours of $r_i$ flank a vertex $v$ on the new cycle.
Then $N(v)\subseteq N(r_i)$ by Proposition~\ref{bound}.
By Lemma~\ref{hh:three} there is only one singleton on the new cycle,
so $d(v)<k$ by Lemma~\ref{hh:complete}. Since $z\notin N(r_i)$ and $N(z)=X$, we have $v\notin X$.
Also $d(v)<d(z)$, and \eqref{hh:incomplete} excludes $v\in V(H)$.
Hence $v=y$.

\begin{lemma}\label{hh:sone}
Suppose $k=d(z)=K\ge6$, $s=1$, $Y=\{z,y\}$ and $d(y)=k-1$.
Then $G$ is Hamiltonian.
\end{lemma}
\begin{proof}
Here $c=3k$ and $q=k-1$. By \eqref{hh:incomplete}, every vertex
of $H$ has degree at least $k$. Number the paths starting just
after $y$. Since $y$ sees both flanking marks, the unique mark
it misses is $w_p=x_{p+1}$ for some $1\le p<q$. There is exactly
one long path, of order three.

The only possible decreasing arc is $p+1\to p$. Indeed, the inner
arc of any decreasing arc contains $y$, so $y$ must miss both boundary
marks by Lemma~\ref{arc}. These marks must therefore coincide at $w_p$.
Suppose $i\to j$ with $i<j$. By reversal
if necessary, assume $L_i$ is short. On the cycle
$x_i\bv w_j\,z\,w_i\fv r_j\,\ell_i x_i$
the only omitted vertex is $r_i$, of degree $k$ as shown above.
If two of its neighbours flanked a vertex, this vertex would
have to be $y$ by the observation following \eqref{hh:incomplete}
with $b=s=1$. This would give $N(y)\subseteq N(r_i)$, although
$r_i$ misses both $x_i$ and $w_j$, which are distinct. Thus the
$k$ neighbours of $r_i$ occur every third step. Reading backwards from $w_i$
we meet $z,w_j$ and then $\ell_{j+1}$ if $j<q$, or $y$ if $j=q$.
The former would give a decreasing arc $j+1\to i$ different from
$p+1\to p$, and the latter is impossible since $y$ misses $r_i$.

Thus $r_p\ell_{p+1}$ is the unique cross edge, and
Lemma~\ref{onearc}(1) gives a Hamilton cycle.
\end{proof}

\begin{lemma}\label{hh:szero}
Suppose $k=d(z)=K\ge5$, $s=0$, $Y=\{z,y\}$ and $d(y)<k$.
Then $G$ is Hamiltonian.
\end{lemma}
\begin{proof}
By \eqref{hh:incomplete}, every vertex of $H$ has degree at least
$k+1$. Proposition~\ref{bound} therefore precludes any longest cycle
from omitting such a vertex. We apply Lemma~\ref{smalllambda}(1)
with $P=z$, the $k$ marks of $X$ and the exceptional singleton $y$.
The excess over the ordinary gaps is $\lambda=2$, and no cycle through $z$
can omit just one ordinary interior vertex and no other vertex.
To check $d(y)\ge4$, first use the additional assertion of that lemma.
A vertex $v$ of the resulting two-vertex component of $G-X$ has
degree $k+1$. The stable triple $z,y,v$ gives $d(y)\ge k-1\ge4$,
as required.
\end{proof}

\medskip\noindent\emph{One omitted vertex.}
For $c=n-1$, choose $z$ of maximum degree among the vertices
that can be omitted. From now on $k=d(z)$, which need not equal $|X|$. By Proposition~\ref{bound}, $k\le K$. In
\texttt{one.cpp} the roots are all gap lists of sum $c$ with $k$
parts, each at least two, up to rotation and reversal. The marks are
exactly the neighbours of $z$.

For $n\in\{17,19,20\}$ we can exclude $k=K$. Indeed, in this case
$s=3k-n+2$ and $n-1-3k$ both belong to $\{0,1\}$, and
$k\ge5+s$. By Proposition~\ref{bound}, the hopping set is $N(z)$ for every maximizing
choice of $z,C$. By Lemma~\ref{lem:nosingle} some such choice
has a singleton. By Lemmas~\ref{hh:complete} and~\ref{hh:three},
$Y=\{z,y\}$ with $d(y)<k$. For $s=0$, apply Lemma~\ref{hh:szero}.
For $s=1$, the exchange following \eqref{hh:incomplete} gives
$d(y)=k-1$, contrary to Lemma~\ref{hh:sone}. All other values
from the lower bound on the minimum degree through $K$ are included.

\subsection{Testing the completions}\label{sec:tests}
We describe the deductions used to force or forbid edges and the
branching rule used when no further deduction is available.
The table at the end gives the counts for each order.

The two enumerations use \texttt{core.h}. At a node let $P$ be the
graph of required edges and $Q$ that of possible edges, so
$P\subseteq G\subseteq Q$. Initially $P$ contains the cycle and
the prescribed edges, and $Q$ omits the prescribed nonedges.
Each vertex $v$ has an interval of allowable degrees. Intersect it
with $[d_P(v),d_Q(v)]$. If the upper bound is $d_P(v)$, forbid
all undecided edges incident with $v$. If the lower bound is $d_Q(v)$,
require them all. Bounds on a sum of degrees give bounds
on each summand using the opposite bounds on the others. We repeat
the following deductions until stable, rejecting inconsistent
intervals and conflicts between required and forbidden edges.

\medskip\noindent\emph{Degree sums and path covers.}
Suppose $uv$ is a nonedge in a completion $G$. Let $a$ count common
neighbours in $P$ and let
$B$ consist of vertices different from $u,v$ missing both in $P$.
Let $a',b'$ be the analogous counts in $G$. Applying
\eqref{pathinterval} with the full neighbourhoods gives
$b'\ge R(a'-1)$ and hence
\[
 |B|\ge R(a-1),\qquad
 d(u)+d(v)=n-2+a'-b'\le n-1-(R-1)\max\{0,a-1\}.
\]
Here we use $d(u)+d(v)\le n-1$ when $a\le1$. If the lower
bounds on the degrees violate the sum bound, $uv$ must be an edge.
For a fixed nonedge use the $0$-dual closure condition as above.
At least $\max\{1,a-1\}$ members of $B$ must miss both ends and have
degree at most $|B|+1$. If only that number can do so, impose
both nonedges and the upper bound. Apply $\sigma_3(G)\ge n-2$ to each
forced stable triple. If the sum of the upper bounds of
three vertices is too small and two pairs are nonedges, the
third pair is an edge.

For a nonempty set $A$ tested by the program we require at most
$|A|$ components in $Q-A$ and
\[
             \sum_{v\notin A}\max(0,2-d_{Q-A}(v))\le 2|A|.
\]
Indeed, each term is a lower bound on the number of end incidences
at $v$ in a path cover of $G-A$ as in \eqref{cover}, counting a
singleton twice. Equality forces every edge of $Q-A$ incident with
a vertex of degree at most two in $Q-A$ to belong to the cover.
We test the set of marks and, for $R=1$ and $k=K$, also $N_Q(y)$ for $y\in Y$.

\medskip\noindent\emph{With an exterior component $H$.}
We impose independence of successors, their pair and triple
bounds from Lemma~\ref{lem:outer}, and the corresponding facts
in reverse. For incompatible pairs we use $c+r$ from shifts
$0,1$. The proof of that lemma forbids a neighbour of $u_j$
at any of the first $t_{ij}$ positions after $x_i$ for $i\ne j$.
This restriction applies even if the first $t_{ij}$ positions extend
beyond the block beginning at $u_i$: the arc $x_i\fv x_j$ has
length at least $t_{ij}+1$, and the exchange omits fewer than
$t_{ij}$ vertices.

A path of length $b$ between two gap interiors $i,j$, internally
outside $C$ and avoiding $H$, gives the two distance bounds
\[
 p+q\ge t_{ij}+1+b,\qquad
 L_i+L_j-p-q\ge t_{i+1,j+1}+1+b
\]
by the exchange following Lemma~\ref{lem:outer}. Here $p,q$ are the
initial distances. By \eqref{cover} some connecting path exists,
so these inequalities must hold for $b=1$ for some pair of positions.
A violation for $b=1$ forbids an edge,
and a violation for $b=2$ forbids a common neighbour off $C$.
Two successors cannot share a neighbour in the remaining exterior.
For each remaining exterior vertex, its neighbours on $C$ are
nonconsecutive, and both their successors and their predecessors
form stable sets. Adjacent exterior vertices cannot attach at consecutive
positions. Each assertion follows by inserting the exterior
path or by joining two marks through it and their successors by
the proposed edge.

\medskip\noindent\emph{With one omitted vertex.}
The successor and predecessor sets are both stable.
Every singleton of $C-N(z)$ can be omitted in place of $z$ and thus has degree at most $k$.
Two singletons and $z$ would violate the degree sum if $3k<n-2$.
For $k=K$ the hopping set equals $N(z)$, so the singletons have
all their neighbours there, and \eqref{pred} applies.

Two successors have degree sum at least $n-2-k$ by using $z$,
and at most $c$ by the shifts $0,1$. We need a sharper bound when
$3\le k<K$. Assume this for the moment. Write
$\lambda=c-3k$ and label the neighbours $x_i$ of $z$ in cyclic
order. Put $u_i=x_i^+$ and let $B_i$ be the block from $u_i$ up to
and including $x_{i+1}$, of order $L_i$. For any nonadjacent
$v,w$ outside $N[z]$, we have
\begin{equation}\label{lastpair}
                 d(v)+d(w)\ge2k+\lambda-1
\end{equation}
by using $z$. Since $\lambda\ge2$, the set $D$ of vertices outside
$N[z]$ of degree at most $k$ is therefore a clique. Every vertex
that can be omitted instead of $z$ belongs to $D$ if it lies
outside $N[z]$.
Use the rows of Lemma~\ref{lem:outer}, in the same block order.
An earlier entry exceeding a later one by one gives a Hamilton cycle
by the exchange there, using $z$. A difference of two puts the
intervening vertex in $D$, since the same cycle omits just that vertex.
Likewise $u_j$ with $j\ne i$ can see position two of $B_i$ only if
$u_i\in D$, by deleting $u_i,x_ju_j$ and inserting $x_izx_j,u_i^+u_j$.

Erase position two from each row in its own block. In $B_i$,
the two rows shifted by $0$ and $1$ now occupy disjoint subsets
of $[3,L_i+1]$, with position two also available if $u_i\in D$.
At most one successor belongs to $D$, since $D$ is a clique.
Restoring the two erased entries gives
\begin{equation}\label{two-up}
 d(u_a)+d(u_b)\le 2+\sum_i(L_i-1)+1=c-k+3
 \qquad(a\ne b).
\end{equation}
Adding the bounds for two pairs with a common successor and subtracting
\eqref{lastpair} for the other pair gives
$2d(u_i)\le2(c-k+3)-(n-2-k)$ for each $i$.

If $\lambda\ge6$ and $D$ contains an end of
a gap, orient the cycle so that it is a successor. All the other
successors then have degree at least $k+\lambda-1$. If $D$ is
nonempty but contains no end, no gap is a singleton: its sole
interior vertex could be omitted. A vertex in $D$ misses at least
$k$ of the $2k$ ends. In one orientation it therefore misses at
least two successors, both of degree at least $k+\lambda-1$.
In either case \eqref{two-up} gives $2(k+\lambda-1)\le c-k+3$, or $\lambda\le5$.
Thus for $\lambda\ge6$ the set $D$ is empty, and $(*)$ holds with
$P=z$. Applying \eqref{shifted} with three rows as in the proof
of Lemma~\ref{blocks} gives
$3(2k+\lambda-1)\le2(c+3)$, so $\lambda\le9$.
We apply these bounds in both orientations.

For every $k$, we also use the following exchanges in both orientations,
retaining the notation $u_i=x_i^+$ for each mark $x_i$.
For distinct marks $x_i,x_j$, an edge $u_i u_j^+$ allows us to omit
$u_j$ by the exchange preceding \eqref{two-up}. Along the arc
$u_i\fv x_j$ take $q$ strictly between the ends and $p$ one or
two steps after $q$ up to and including $x_j$. If $u_i p,u_j q$
are present, the cycle
$x_i z x_j\bv p u_i\fv q u_j\fv x_i$
is Hamiltonian or omits only the vertex between $q$ and $p$.
The first case is forbidden. The second imposes degree at most
$k$ on the omitted vertex.

\medskip\noindent\emph{Branching and termination.}
For an undecided pair, we consider both possibilities: the edge is
present or absent. The choice of pair affects only the running time.
A cycle of order $n$ in $P$ rules out the branch. A cycle of
order $n-1$ does the same if $R>1$; if $R=1$, it bounds the degree
of the omitted vertex by $k$. If a forbidden cycle has all but one
of its edges in $P$, the remaining edge is forbidden. If $Q$ is
non-Hamiltonian, then any edge-maximal non-Hamiltonian completion
must equal $Q$. We may also reject a complete assignment if some
nonedge has no Hamilton path between its ends. Any complete assignment
not ruled out by these tests is reported as a survivor.

The cycle tests either extend a path or join two ends of distinct
paths in a linear forest. In the latter test, the two ends of each
path are paired, with a singleton paired to itself. A nonsingleton
end needs one available partner and a singleton needs two.
Until a spanning path is obtained one cannot use the paired end.
Branching on every available partner of a chosen end thus suffices.
The last two ends must be adjacent. To test for a Hamilton path with
prescribed ends, start with an artificial edge joining them.
Reaching a search limit in an auxiliary test yields no deduction.
We use a negative answer only after exhausting all possibilities;
each positive answer comes from a constructed cycle or path. The branching on the
graph itself has no such limit.

\begin{center}
\small
\begin{tabular}{r|rr|rr|rr|rr}
 &\multicolumn{2}{c|}{$h\ge3$}&\multicolumn{2}{c|}{$h=2,r=1$}
 &\multicolumn{2}{c|}{$h=2,r=0$}&\multicolumn{2}{c}{$R=1$}\\
 $n$& roots&nodes&roots&nodes&roots&nodes&roots&nodes\\ \hline
13 & 0 & 0 & 16 & 44 & 40 & 352 & 20 & 7167\\
14 & 0 & 0 & 40 & 174 & 92 & 1056 & 23 & 59171\\
15 & 14 & 0 & 92 & 874 & 175 & 2187 & 42 & 45281\\
16 & 0 & 0 & 175 & 773 & 351 & 5940 & 54 & 213428\\
17 & 74 & 362 & 211 & 636 & 419 & 8739 & 43 & 1821\\
18 & 192 & 1967 & 161 & 1337 & 406 & 8666 & 115 & 255541\\
19 & 9 & 589 & 406 & 1260 & 882 & 19495 & 123 & 16577\\
20 & 14 & 1650 & 882 & 1496 & 1883 & 62977 & 156 & 3234\\

\end{tabular}
\end{center}

The table gives the number of roots admitted by the initial
configuration tests and the number of calls to the main branching routine.
For $h\ge2$ the first propagation precedes this routine, so a
root can contribute zero nodes. For $R=1$ propagation is included
in the routine. There were no survivors. The program \texttt{reproduce.py} rebuilds the executables and compares the
counts with the supplied logs.

\begin{proof}[Proof of Proposition~\ref{full}]
Among counterexamples of minimum order, choose $G$ with as many
edges as possible. Proposition~\ref{small:result} and the observation
following its proof give $13\le n\le20$. By Lemma~\ref{lem:outer-cut},
every two-vertex cut isolates a vertex. By Proposition~\ref{enum:edge}
and Corollary~\ref{near}, every longest cycle is dominating.
Proposition~\ref{nearfull} gives $c=n-1$, which the last search excludes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $3\le n\le20$]
\renewcommand{\qedsymbol}{$\blacksquare$}
As $3\delta(G)\ge n-2$, inequality~\eqref{triple} holds. The assertion follows from
Proposition~\ref{full}.
\end{proof}

\section*{Declaration on the use of generative AI}
The author used ChatGPT to explore proof strategies, develop and check
arguments, review the literature, and revise the manuscript. The author
takes responsibility for the mathematical results and their presentation.

\section*{Data availability}
The source code, reference outputs and reproduction script for
the finite verification are included in the accompanying archive.
\end{document}